%% file: tilt.tex
\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Real moments, large deviations and signs of Rademacher multiplicative sums}
\newcommand{\TitleLines}{Real moments, large deviations and signs\\[.12em] of Rademacher multiplicative sums}
\newcommand{\ShortTitle}{Real moments and signs of multiplicative sums}
\input{style.tex}

\newcommand{\Qt}{\mathbb Q}
\newcommand{\Et}{\mathbb E}

\newcommand{\St}{\mathcal S}
\newcommand{\kt}{\mathcal K}
\newcommand{\Sh}{\widetilde{\mathcal S}}
\newcommand{\wh}{\widehat}
\newcommand{\sfA}{\mathsf A}
\newcommand{\sfC}{\mathsf C}
\newcommand{\sfT}{\mathsf T}
\newcommand{\Bo}{\mathcal B}
\newcommand{\gn}{\gamma_{\rm E}}

\newcommand{\clt}{\Longrightarrow}
\newcommand{\gno}{\mathcal N}

\DeclareMathOperator{\sgn}{sgn}

\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) be completely multiplicative with independent fair signs
at the primes. We study three sums up to \(X^u\), for \(0\le u\le1\).
For the sum of \(f(n)/\sqrt n\) we obtain asymptotic formulas
for all fixed positive real moments of each signed part, and for
the probabilities of large values of either sign. We also obtain
probabilities below the typical scale, down to any fixed positive
power of \(\log X\), and a local limit on taking logarithms.
For the sum
of \(\mu^2(n) f(n)/\sqrt n\) and the sum of \(f(n)\) divided by
\(X^{u/2}\), we obtain corresponding formulas above the first
moment. The constants are moments of continuous random functions
given by inverse Laplace transforms. The formulas include maxima
over the full range of \(u\). We change the prime probabilities
using a real Euler product and bound Fourier integrals uniformly
in \(u\) by revealing the primes in increasing order.
Under the original probabilities the logarithm of the absolute
value of the first sum satisfies a central limit theorem. On
every fixed arithmetic progression in \(\log\log x\), each
finite sign pattern of this sum occurs with a positive limiting
frequency almost surely. We give a strong Gaussian approximation
for these counts with strictly positive variance and obtain
both signed upper
envelopes on the scale of the law of the iterated logarithm.
\end{abstract}
\begingroup\small\linespread{.96}\selectfont
\tableofcontents
\endgroup
\input{intro.tex}
\input{law.tex}
\input{products.tex}
\input{band.tex}
\input{inversion.tex}
\input{limits.tex}
\input{support.tex}
\input{small.tex}
\input{levels.tex}
\input{constants.tex}
\input{signs.tex}
\input{coupling.tex}
\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, prepared the text
and conducted the literature searches and internal reviews.
It used Lean to check finite identities for the change of prime
probabilities and the pair expansion in Section~\ref{sec:constants},
and Python for finite checks including the third moments.
The analytic and probabilistic arguments rely on the written proofs.
No independent review is claimed.
\phantomsection\addcontentsline{toc}{section}{References}\input{references.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

%% file: intro.tex
\section{How often is a weighted sum negative?}\label{sec:intro}

Let \(f(p)\) be independent signs with probabilities \(1/2,1/2\),
indexed by the primes, and extend \(f\) completely multiplicatively.
Put \(g(n)=\mu^2(n) f(n)\), where \(\mu\) is the M\"obius function.
Consider
\[
           S(x)=\sum_{n\le x}\frac{f(n)}{\sqrt n}.
\]
Each square contributes a positive term. In particular with
\(H_m=\sum_{k\le m}1/k\) and \(L=\log X\),
\begin{equation}\label{eq:first}
 S(X)=\sum_{d\le X}\frac{g(d)}{\sqrt d}
               H_{\lfloor\sqrt{X/d}\rfloor},\qquad
 \EE S(X)=H_{\lfloor\sqrt X\rfloor}=\tfrac12 L+O(1).
\end{equation}
Orthogonality on the squarefree integers gives
\begin{equation}\label{eq:second}
  \EE S(X)^2=\sum_{d\le X}\frac{\mu^2(d)}d
                      H_{\lfloor\sqrt{X/d}\rfloor}^2
       \sim \frac{6}{\pi^2}\frac{L^3}{12}.
\end{equation}
Indeed, replacing the harmonic number by \(\tfrac12\log(X/d)\)
costs \(O(L^2)\) in the sum of squares. Partial summation with
\(\sum_{d\le x}\mu^2(d)/d=(6/\pi^2)\log x+O(1)\) gives the result.

The mean is itself much larger than most values of \(S(X)\).
Atherfold, Gerspach and Hamdan \cite[Proposition 1.5]{AGH}
showed that \(\EE |S(X)|^r\ll_r L^{r(r+1)/2}\) for \(0\le r\le1\).
In particular \(S(X)/L\to0\) in probability.
Angelo and Xu \cite[Theorem 1.2]{AXosc} proved that \(S(x)\)
changes sign infinitely often almost surely, answering the question
following \cite[Theorem 1.2]{Ay2}. How often do we see a negative
sum? How much does that side of the distribution contribute to
\eqref{eq:second}?

\subsection{Signs at typical values}

Write \(\ell=\log L\), \(x_s=\exp(\exp s)\) and
\(\Sigma(s)=\sgn S(x_s)\). All logarithms are natural.
The sum \(S(x)\) is nonzero for \(x\ge1\). In \eqref{eq:first}
the square roots of distinct squarefree integers are linearly
independent over \(\Q\), and the coefficient of 1 is positive.
For completeness, on adjoining the square roots of successive
primes, each new root is outside the preceding field. Otherwise
it would be an eigenvector for all preceding sign flips, hence a
rational multiple of a product of the preceding roots, impossible
on squaring. This proves by induction both the monomial basis and
the existence of the sign flips.

\begin{thm}\label{th:sign}
For any \(m\ge1\) and fixed \(0=h_1<\cdots<h_m\), the vector
\((\Sigma(s+h_i))_{i\le m}\) tends in law as \(s\to\infty\)
to a law \(\pi_{\boldsymbol h}\) giving positive mass to each
sign vector. Jointly,
\begin{equation}\label{eq:clt}
       \frac{\log|S(x_s)|-s/2}{\sqrt s}
            \ \clt\ \gno(0,1)
\end{equation}
with the normal independent of the limiting signs.
Almost surely the empirical law of the vectors with \(s\) uniform
on \([0,T]\) tends to \(\pi_{\boldsymbol h}\) as \(T\to\infty\).
The same holds for \(s=s_0+nh\), \(1\le n\le N\), as \(N\to\infty\),
for any fixed \(s_0\in\R\) and \(h>0\).
\end{thm}

For example, the proportion of negative sums with respect to
\(dx/(x\log x)\) on \([e,X]\) tends almost surely to a constant
strictly between zero and one. Taking \(h_2=h=1\) shows that the
number of sign changes of \(S\) up to \(X\) is almost surely
\(\gg\log\log X\) for all sufficiently large \(X\).
The frequencies count observations on the prescribed scale.
There can be other changes between observations.

The discrete frequencies have nontrivial fluctuations. We state
the approximation for each fixed counting problem separately.

\begin{thm}\label{th:asip}
Fix the offsets and the progression of Theorem~\ref{th:sign}.
For any nonempty proper subset \(E\subset\{-1,1\}^m\) put
\(p_E=\pi_{\boldsymbol h}(E)\) and
\[
  N_E(k)=\#\{1\le n\le k:
         (\Sigma(s_0+nh+h_i))_{i\le m}\in E\}.
\]
There are a constant \(\sigma_E>0\) and a coupling of the prime
signs with a standard Brownian motion \(B_E\) such that almost
surely
\[
           N_E(k)=k p_E+\sigma_E B_E(k)+O((\log k)^2)
                                    \qquad(k\to\infty).
\]
\end{thm}

For instance take the two offsets \(0,h\) and the set of the
two opposite-sign pairs. The number of changes on this progression
satisfies a central limit theorem with positive variance, even
though consecutive pairs share an observation. The variance is
a sum of covariances specified in Section~\ref{sec:couple}.

\begin{thm}\label{th:lil}
For each \(\sigma\in\{-1,1\}\), almost surely
\[
    \limsup_{\substack{x\to\infty\\ \sigma S(x)>0}}
     \frac{\log|S(x)|-\tfrac12\log\log x}
      {\sqrt{2\log\log x\,\log\log\log\log x}}=1 .
\]
\end{thm}

\subsection{The constants for each sign}

Two other sums enter when we retain just the first contribution
from each squarefree \(d\) in \eqref{eq:first}, or count the
integers with a given \(d\) without the harmonic weight. Put
\[
       A(x)=\sum_{n\le x}\frac{g(n)}{\sqrt n},\qquad
       C(x)=\frac1{\sqrt x}\sum_{n\le x}f(n)
           =\sum_{d\le x}\frac{g(d)}{\sqrt d}
                  \frac{\lfloor\sqrt{x/d}\rfloor}{\sqrt{x/d}}.
\]
Write \(v_+=\max(v,0)\), and let \(Y_X\) be one of
\(2S(X)/L,A(X),C(X)\).

\begin{thm}\label{th:scalar}
Fix \(r>0\) for \(2S(X)/L\), or \(r>1\) for \(A(X),C(X)\).
For \(\sigma\in\{-1,1\}\) there is a constant \(c_\sigma(r)>0\)
depending also on the choice of sum, the same for \(A,C\),
such that
\begin{align}
 \EE(\sigma Y_X)_+^r
       &\sim c_\sigma(r)\, L^{r(r-1)/2},\label{eq:moment}\\
 \PP(\sigma Y_X>e^b L^{r-1/2})
       &\sim \frac{c_\sigma(r)}{r\sqrt{2\pi\ell}}\,
          e^{-rb-b^2/(2\ell)} L^{-r^2/2} .\label{eq:level}
\end{align}
The second assertion holds uniformly for \(|b|\le D\sqrt\ell\)
for any fixed \(D>0\).
\end{thm}

The two constants for \(2S(X)/L\) at \(r=2\) sum to \(2/\pi^2\)
by \eqref{eq:second}. Thus the negative side accounts for a strictly
positive proportion of that second moment. At \(r=1\) their
difference is one by \eqref{eq:first}. In particular
\(\EE|S(X)|/\EE S(X)\) tends to a finite number strictly greater
than one. At any fixed \(c>1/2\), the probability that
\(C(X)>(\log X)^c\) has order
\((\log X)^{-(c+1/2)^2/2}/\sqrt\ell\). The theorem also gives
its leading coefficient by taking \(r=c+1/2\).
For \(1/2<c<3/2\), the order of the two-sided probability
also follows from the uniform tail estimate in
\cite[Theorem 1.3]{PoulyCritical}. That estimate reaches down
to the typical scale \(\ell^{-1/4}\) of both \(A(X)\) and
\(C(X)\), where the two sums have a joint limit after rescaling
\cite[Theorem 1.2]{PoulyCritical}.

The powers in \eqref{eq:moment} for \(A,C\) with \(1<r\le2\)
are those of \cite[Theorems 1.1 and 1.2]{AGH}. At \(r=1\)
those authors show that the absolute moments instead have order
\(\ell^{3/4}\). Thus the strict lower endpoint for these two sums
is essential. In the next section we give formulas for
\(c_\sigma(r)\) and \(\pi_{\boldsymbol h}\), together with a version
for large values of whole paths.

\subsection{Small values of the weighted sum}

For \(S\) we can also go below its typical size. The next
statement concerns a probability near zero and a local probability
on the logarithmic scale.

\begin{thm}\label{th:small}
Fix \(-1/2<r<0\), \(D>0\) and a sign \(\sigma\).
For a finite positive constant \(d_\sigma(r)\), uniformly
for \(|b|\le D\sqrt\ell\),
\begin{equation}\label{eq:smalldev}
   \PP(0<2\sigma S(X)\le e^b L^{r+1/2})
      \sim\frac{d_\sigma(r)}{|r|\sqrt{2\pi\ell}}\,
            e^{-rb-b^2/(2\ell)}L^{-r^2/2}.
\end{equation}
At \(r=0\), for each fixed interval \(I\) of positive finite
length, uniformly in the same window,
\begin{equation}\label{eq:central}
 \PP\left(\sigma S(X)>0,\,
         \log(2|S(X)|)-\ell/2-b\in I\right)
    \sim \frac{|I|\,\pi_{(0)}(\sigma)}{\sqrt{2\pi\ell}}
                           e^{-b^2/(2\ell)} .
\end{equation}
\end{thm}

Thus for every fixed \(c>0\) other than \(1/2\) the rarer side
of the threshold \(L^c\) in \(|S(X)|\), with either sign specified,
has order \(L^{-(c-1/2)^2/2}/\sqrt\ell\).
Equation~\eqref{eq:smalldev} stops short of bounded thresholds.
It does not assert an estimate for negative moments of the
discrete sum.

%% file: law.tex
\section{The paths that determine the constants}\label{sec:law}

\subsection{Changing the prime probabilities}

Set \(a(r)=r(r-1)/2\) and write
\[
  F_x(s)=\prod_{p\le x}(1+ f(p)p^{-s}),\qquad
  F_x=F_x(1/2),\qquad F=F_X.
\]
We use the same subscript for the analytic function with argument
displayed and its positive value at \(1/2\) without argument.
On the signs up to \(X\) put \(d\Qt_r=F^r\,d\PP/\EE F^r\).
This gives consistent probabilities as \(X\) increases.
The signs stay independent and their new means are
\[
       \Et_r f(p)=\tanh\big(r\operatorname{arctanh}(p^{-1/2})\big)
                 =r p^{-1/2}+O_r(p^{-3/2}).
\]
Here \(\Et_r\) denotes expectation under \(\Qt_r\).
For every fixed real \(r\),
\begin{equation}\label{eq:mertens}
 \EE F^r\sim \alpha(r)L^{a(r)},\qquad
 \alpha(r)=e^{\gn a(r)}
    \prod_p (1-p^{-1})^{a(r)}
    \frac{(1+p^{-1/2})^r+(1-p^{-1/2})^r}{2},
\end{equation}
where \(\gn\) is Euler's constant. Each factor in the last
product is \(1+O_r(p^{-2})\), so this follows from Mertens' theorem.

The identity
\begin{equation}\label{eq:idea}
          \frac{\EE(\sigma Y_X)_+^r}{\EE F^r}
               =\Et_r\left(\frac{\sigma Y_X}{F}\right)_+^r
\end{equation}
suggests looking for a limiting random function after dividing
the sums by \(F\). Under \(\Qt_r\), \(\log F\) has mean
\((r-1/2)\ell+O_r(1)\) and variance \(\ell+O_r(1)\).
This explains the level in \eqref{eq:level}. To compute the
probability we shall need a local limit on intervals of length
one for the logarithm, jointly with the ratios in \eqref{eq:idea}.

\subsection{A real noise and two inverse transforms}

Let \(B\) be standard Brownian motion on \([0,1]\). For \(z\in\C\)
put
\begin{equation}\label{eq:G}
 G_r(z)=\exp\left\{
    \int_0^1(e^{-zt}-1)\frac{dB(t)}{\sqrt t}
   +\int_0^1\left[r(e^{-zt}-1)-\tfrac12(e^{-2zt}-1)\right]\frac{dt}t
                  \right\}.
\end{equation}
We use the entire version, obtained for example by expanding the
exponentials. The expected sum of the suprema of the absolute
values of the random series terms on every fixed disc is finite.
For \(z=1+i\tau\), define
\begin{equation}\label{eq:K}
       K_{r,j}(u)=\lim_{n\to\infty}
         \frac1{2\pi}\int_{-2^n}^{2^n}
                   e^{uz}G_r(z)\frac{d\tau}{z^j}.
\end{equation}
We use \(j=2\) for \(r>-1/2\), and \(j=1\) for \(r>1\).
The limit is almost surely locally uniform in \(u\in\R\).
It is real and vanishes on \(u\le0\).

On \(0\le u\le1\) put
\[
   \sfA_X(u)=A(X^u),\qquad \sfC_X(u)=C(X^u),\qquad
   \sfT_X(u)=\frac{2S(X^u)}L .
\]
Our path notation pairs each sum with its limit,
\begin{equation}\label{eq:paths}
 (\St_X,\kt_r)=
 \begin{cases}
     (\sfT_X,K_{r,2}), & -1/2< r\le1,\\
     ((\sfA_X,\sfC_X,\sfT_X),(K_{r,1},K_{r,1},K_{r,2})),&r>1 .
 \end{cases}
\end{equation}
Use the space \(\Bo\) of bounded functions on \([0,1]\) with one
or three real coordinates and the supremum norm, taking the maximum
over coordinates. We retain the exact sums at all endpoints.
There are no measurability issues with weak convergence here.
Along any sequence of \(X\)'s the countably many finite supports
of the path laws together with the continuous functions lie in a
closed separable subspace.

\begin{thm}\label{th:ratio}
With the conventions in \eqref{eq:paths}, under \(\Qt_r\),
\[
    \left(\frac{\St_X}{F},
      \frac{\log F-(r-1/2)\ell}{\sqrt\ell}\right)
              \clt (\kt_r,N)
\]
where \(N\) is a standard normal independent of the noise in
\eqref{eq:G}. For \(r>0\) the \(r\)-th powers of the norms of the
first coordinates are uniformly integrable. The asserted properties
of \eqref{eq:K} hold, and for \(r>1\),
\[
          K_{r,2}(u)=\int_0^u K_{r,1}(v)\,dv .
\]
At any finite list of distinct positive times in \((0,1]\) the
joint law of the available \(K_{r,j}\), counting \(K_{r,1}\) only
once per time, is equivalent to Lebesgue measure.
\end{thm}

Thus with the appropriate \(j\) in \eqref{eq:paths},
\begin{equation}\label{eq:constants}
 c_\sigma(r)=\alpha(r)\,\EE(\sigma K_{r,j}(1))_+^r,\qquad
 \pi_{\boldsymbol h}=\operatorname{Law}
  \left((\sgn K_{0,2}(e^{h_i-h_m}))_{i\le m}\right).
\end{equation}
For the small values we will obtain
\begin{equation}\label{eq:dconst}
   d_\sigma(r)=\alpha(r)\,\EE\left[
         \one_{\{\sigma K_{r,2}(1)>0\}} |K_{r,2}(1)|^r\right]
                           \qquad(-1/2<r<0).
\end{equation}
The Gaussian expectations here and below refer to \(B\).
The joint law in Theorem~\ref{th:ratio} gives positivity for
all the constants and sign probabilities in \eqref{eq:constants}.

\subsection{A path version of the large deviation}

\begin{thm}\label{th:local}
Let \(r>0\) with the coordinates of \eqref{eq:paths}.
For any continuous \(\Phi:\Bo\to\R\) homogeneous of degree \(r\)
under positive scalar multiplication,
\begin{equation}\label{eq:homo}
       L^{-a(r)}\EE\Phi(\St_X)\ \longrightarrow\
                                \alpha(r)\EE\Phi(\kt_r).
\end{equation}
For a bounded continuous \(\Psi:\Bo\to\R\) vanishing on some
neighbourhood of zero, uniformly for \(|b|\le D\sqrt\ell\) at
each fixed \(D>0\),
\begin{align}
 &\sqrt{2\pi\ell}\,e^{rb+b^2/(2\ell)}L^{r^2/2}
             \EE\Psi\left(\frac{\St_X}{e^b L^{r-1/2}}\right)
 \ \longrightarrow\
        \alpha(r)\int_0^\infty \EE\Psi(t\kt_r)\,
                         \frac{dt}{t^{1+r}} .\label{eq:vague}
\end{align}
This holds also for indicators of Borel sets separated from zero
whose boundaries have measure zero on the right.
\end{thm}

In particular the formulas of Theorem~\ref{th:scalar} hold with
\((\sigma Y_X)_+\) replaced by the maximum of the positive part
of the corresponding signed path, with the same replacement in
\eqref{eq:constants}. Indeed the positive maximum is homogeneous of
degree one and a ray crosses a positive level at most once.
The same reasoning applies to simultaneous level conditions at
a fixed finite list of times.

For instance, condition on \(\sigma\sfC_X(1)>e^b L^{r-1/2}\)
for \(r>1\). Then \(\St_X/|\sfC_X(1)|\) tends in law to
\(\kt_r/|K_{r,1}(1)|\) under the probability law weighted by
\((\sigma K_{r,1}(1))_+^r\) and normalized to total mass one.
The normalized excess \(|\sfC_X(1)|/(e^b L^{r-1/2})\) has an
independent limiting tail \(v^{-r}\), \(v\ge1\). Both conclusions
follow by changing variable from \(t\) to \(t|K_{r,1}(1)|\)
in \eqref{eq:vague}. The time parameter covers the entire range of
powers of \(X\), so in this limit the paths retain randomness even
after matching their endpoints.

\subsection{Comparison with earlier work and plan}

Atherfold, Gerspach and Hamdan \cite[Section 1.2]{AGH} explain how
the frequency zero of a random Euler product influences the moments
of \(A,C\). In their Section 7.1, (7.4)--(7.5), they already
change measure using a real power of an Euler product on a block
of primes. We apply this change to the full product at \(1/2\)
and keep the joint law of the ratios of the sums to this product.
Their Corollary 1.3 and the question following it
concern large multiples of the typical size. Our formulas for these
two sums concern levels strictly above \((\log X)^{1/2}\) by a
fixed power of \(\log X\). At such levels we obtain equivalents,
including the separation by sign. At the pointwise almost sure
scale, see Atherfold \cite[Theorems 1--3]{Ath} and Gou and Xu
\cite[Theorems 1.1 and 1.5, Remark 1.2]{GouXu}. Their Corollary 1.6
gives the lower bound \(\gg\log\log X\) for sign changes in both
\emph{unweighted} sums, of \(f\) and of \(g\).
For \(S\), the additional harmonic
factor yields a different range and allows us to reach the original
law directly. Angelo and Xu \cite[Lemma 2.1]{AXosc} use joint
normal approximations to differences of log Euler products at
well separated real arguments. We shall work at bounded ratios
of logarithms of cutoffs, where the residual profile in
\eqref{eq:K} is needed.

For the unweighted sum of \(g\), Harper, Nikeghbali and Radziwi\l\l\
\cite[Theorem 4]{HNR} and Heap and Lindqvist \cite[Theorem 4]{HL}
give asymptotics for integer moments in their respective ranges.
Harper \cite[Theorem 2]{Har2} treats real high moments of this
sum. That model has a different transition. We will encounter
the same arithmetic factor as in \cite[(13)]{HL} when computing
integer moments, but a different volume, owing to the three
weights used here.

To see the source of the two limits, put \(z=1+i\tau\) and consider
the three factors from Perron's formula,
\begin{equation}\label{eq:kernels}
        \frac1z,\qquad
        \frac{\zeta(1+2z/L)}{L/2+z},\qquad
        \frac{2\zeta(1+2z/L)}{Lz}.
\end{equation}
All multiply \(e^{uz}F_X(1/2+z/L)\). For fixed \(z\) the first
two factors tend to \(1/z\), the third to \(1/z^2\).
The product divided by \(F\) converges to \(G_r(z)\) under
\(\Qt_r\). To justify retaining these frequencies we need a bound
on a maximum of oscillatory integrals. On
\(U\le|\tau|\le2U\), \(1\le U\le L\), we split the primes
at \(\exp(L/U)\). For the larger primes we estimate the maximum
over \(u\) by using a single majorant for the conditional variances
on a grid. The small primes supply the remaining factor, which
becomes small relative to \(F\) for the stated ranges of \(r\).

Section~\ref{sec:prod} studies bounded frequencies, and
Section~\ref{sec:band} proves the maximal estimate.
Sections~\ref{sec:perron} and~\ref{sec:limits} carry out the
inversion and remove an initial segment of the primes from the
ratios. Section~\ref{sec:support} uses translations of the noise
to prove the assertions on signs and absolute continuity.
For small values Section~\ref{sec:small} tests a conditional
variance by a positive Laplace integral.
Section~\ref{sec:levels} returns the initial primes to the
logarithm of \(F\) for the local limit. We check the constants
by scaling and integer moments in Section~\ref{sec:constants}.
In Section~\ref{sec:signs} we omit the initial primes once more,
this time to separate distant observations of \(S\).
Section~\ref{sec:couple} realizes all the limiting observations
on one white noise and uses the strong approximation theorem of
Cuny, Dedecker and Merlev\`ede \cite{CDM} for the discrete counts.

%% file: products.tex
\section{Ratios of Euler products on compact sets}\label{sec:prod}

Put \(t_p=(\log p)/L\), \(z=1+i\tau\) on the inversion line, and
\[
  P_{a,b}(z)=\prod_{a<p\le b}(1+ f(p)p^{-1/2}e^{-zt_p}),\quad
  R_{a,b}(z)=\frac{P_{a,b}(z)}{P_{a,b}(0)},\quad R_X=R_{1,X}.
\]
Thus \(P_{1,X}(0)=F\). We write \(\|Y\|_{q;r}\) for
\((\Et_r|Y|^q)^{1/q}\) for \(q>0\), also below order one.
For a path use the supremum inside the expectation. At \(r=0\)
we also write \(\|Y\|_q\).

\begin{lem}\label{lem:prod}
Fix real \(r\), \(q>0\), \(D>0\). For any subset of the primes up
to \(X\) the corresponding ratio \(R\) satisfies
\[
        \left\|\sup_{|z|\le D}|R(z)|\right\|_{q;r}\ll_{D,q,r}1.
\]
If all the primes used satisfy \(t_p\le1/V\) with \(1\le V\le L\),
the bound holds with \(R(Vz)\), and
\begin{equation}\label{eq:tiny}
              \|R(z)-1\|_{q;r}\ll_{q,r}|z|/V
                                \qquad(|z|\le V).
\end{equation}
For an arbitrary subset and \(\Re z=1\),
\begin{equation}\label{eq:poly}
            \|R(z)\|_{q;r}\ll_{q,r}(2+|z|)^{C_{q,r}}.
\end{equation}
\end{lem}
\begin{proof}
For \(t_p\le1/V\), \(|z|\le D+2\), the local ratio for \(Vz\)
is \(1+ f(p)p^{-1/2}(e^{-Vzt_p}-1)/(1+ f(p)p^{-1/2})\).
Writing this perturbation as \(Y\), we have
\[
  |Y|\ll_D Vt_p/\sqrt p,\qquad
  |\Et_r Y|\ll_{D,r} Vt_p/p,\qquad
  \Et_r |Y|^2\ll_D (Vt_p)^2/p.
\]
Expanding the \(q\)-th power of the modulus about 1 for all
sufficiently large \(p\) bounds its expectation by
\(1+O_{D,q,r}(Vt_p/p)\). The finitely many remaining primes
have bounded factors. Multiply, using
\(\sum_{p\le y}(\log p)/p=\log y+O(1)\).
The submean inequality for the \(q\)-th power of the modulus of
an analytic function bounds the supremum on \(|z|\le D+1\)
by integration on a larger disc. Cauchy's estimate for the
derivative gives \eqref{eq:tiny}.

On the line, apply the same local expansion with
\(|e^{-zt_p}-1|\le\min(2,|z|t_p)\).
The sum of these bounds with weights \(1/p\) is
\(O(1+\log(2+|z|))\) by splitting at \(t_p=1/|z|\) and using
Mertens' estimates. This proves \eqref{eq:poly}.
\end{proof}

Define the centred prime sums
\[
 D_{a,b}=\log P_{a,b}(0)-\Et_r\log P_{a,b}(0)
       =\sum_{a<p\le b}\operatorname{arctanh}(p^{-1/2})
                              (f(p)-\Et_r f(p)).
\]
For \(b\ge3\),
\begin{align}
 \Et_r\log F_b&=(r-1/2)\log\log b+O_r(1),\nonumber\\
 \Et_r D_{1,b}^2&=\log\log b+O_r(1).\label{eq:dmean}
\end{align}
Indeed \(\log(1+f(p)/\sqrt p)=\frac12\log(1-p^{-1})+
f(p)\operatorname{arctanh}(p^{-1/2})\).
The sum of the absolute third central moments is bounded.

\begin{prop}\label{prop:compact}
Under \(\Qt_r\) the functions \(R_X\) converge in law locally
uniformly on \(\C\) to \(G_r\). Jointly, for
\(w=\exp(\sqrt L)\),
\[
 \left(\frac{D_{1,w}}{\sqrt\ell},\frac{D_{w,X}}{\sqrt\ell}\right)
   \clt (N_1,N_2),
\]
where the two normals are independent of each other and of the
limiting noise and each has variance \(1/2\) and mean zero.
For finitely many fixed \(0<u\le1\) one may include
\begin{equation}\label{eq:lates}
    \log(F_X/F_{X^u})\ \clt\
        \int_u^1\frac{dB(t)}{\sqrt t}
                     +(r-1/2)\log(1/u)
\end{equation}
with the same noise as in \(G_r\).
\end{prop}
\begin{proof}
On a fixed compact set the logarithm defined by continuation from
\(z=0\) is available for all large \(X\), since each Euler factor
then has perturbation of modulus less than one. We have
\begin{align*}
 \log R_X(z)
    &=\sum_{p\le X}\frac{f(p)-\Et_r f(p)}{\sqrt p}(e^{-zt_p}-1)\\
    &\quad+\sum_{p\le X}\frac{r(e^{-zt_p}-1)-
                      (e^{-2zt_p}-1)/2}{p}+o_r(1).
\end{align*}
The higher terms are dominated by a summable multiple of
\(p^{-3/2}\) and tend to zero prime by prime, uniformly on
the compact set. The error in the tilted means is handled in
the same way. For piecewise continuous \(h\) with finitely many
pieces and \(h(t)=O(t)\) at zero,
\[
                 \sum_{p\le X} h(t_p)/p
                        \longrightarrow\int_0^1 h(t)\,\frac{dt}t .
\]
This follows from Mertens' theorem away from zero and the bound
for the sum of \((\log p)/p\) near zero.

Consequently the deterministic part of the expansion tends to the
drift in \eqref{eq:G}. The covariance of each pair of real and
imaginary components of the random part tends to the integral of
the product of the corresponding components of \(e^{-zt}-1\)
against \(dt/t\). Indeed the variance correction
\(O_r(1/p)\) of the sign is summable after the extra weight, and
vanishes in the limit. The centred part of \eqref{eq:lates} has
the same calculation with the function \(\one_{(u,1]}\), and its
drift follows by summing the local expansion in \eqref{eq:dmean}
over just these primes. All covariances of these terms with the
two normalized \(D\)'s are \(O_r(1/\sqrt\ell)\) for fixed
arguments. The latter have disjoint prime supports and the
claimed limiting variances by \eqref{eq:dmean}.

In any fixed real linear combination the largest possible size
of an individual centred summand tends to zero, by first separating
finitely many primes. The triangular array central limit theorem
now gives all joint finite dimensional limits. Lemma~\ref{lem:prod}
and Cauchy's estimates give tightness on compact sets for the ratios.
Exponentiating the logarithms finishes the proof.
\end{proof}

%% file: band.tex
\section{A maximal inequality for one frequency interval}\label{sec:band}

Let \(1\le V\le L\), \(y=\exp(L/V)\). For an interval \(I\)
of length at most \(V\) and a measurable weight \(|w|\le1/V\)
supported on \(I\), put
\[
 J(u)=\int_I e^{iu\tau} w(\tau)P_{y,X}(1+i\tau)\,d\tau.
\]
Use the original probabilities on the primes above \(y\).
The estimate below also applies conditionally if \(w\) depends
on the smaller primes. For a fixed \(D_0\ge1\) write
\(|J|_*=\sup_{|u|\le D_0}|J(u)|\).

\begin{prop}\label{prop:band}
For every such interval, regardless of its position,
\begin{equation}\label{eq:b2}
                 \||J|_*\|_2\ll_{D_0}\log(2V).
\end{equation}
Suppose in addition either \(I\subset\{V\le|\tau|\le2V\}\),
or \(V=L\) and \(I\subset\{U\le|\tau|\le 2U\}\) for some \(U\ge L\).
In the first case set \(U=V\). For any fixed \(p>0\),
\begin{equation}\label{eq:bp}
 \||J|_*\|_p\ll_{D_0,p}
             V^{d(p)}\log(2V)\big(\log(4+U/L)\big)^{C_p},
 \quad d(p)=
   \begin{cases}
     0,&0<p\le2,\\
     2(p-2)/p,&2\le p\le4,\\
     p/4,&p\ge4 .
   \end{cases}
\end{equation}
\end{prop}

\subsection{An estimate for a finite set of times}

We include the martingale argument. Suppose coefficient \(b_{j,p}\)
depends only on signs at primes smaller than \(p\), with a finite
list of primes and \(1\le j\le D\). For
\[
   M=\max_{j,x}\left|\sum_{p\le x} b_{j,p}f(p)\right|,\qquad
   Q=\max_j\sum_p|b_{j,p}|^2,
\]
one has
\begin{equation}\label{eq:mart}
                       \EE M^2\ll \log(2D)\,\EE Q .
\end{equation}
In fact \(\cosh t\le e^{t^2/2}\) gives the exponential
supermartingale for the real part of each sum with compensator
\(t^2\sum |b_{j,p}|^2/2\), and likewise for the imaginary part.
Stopping at the first passage and optimizing \(t\), the chance of
reaching modulus \(a\) with accumulated sum of squares at most \(v\)
is at most \(4\exp(-a^2/(4v))\). This uses both signs of both
parts with threshold \(a/\sqrt 2\). The same bound holds
conditionally for increments after any stopping time.

Stop at the first crossing of \(\lambda\) by any of the sums.
On \(Q\le\eta^2\lambda^2\) no sum has overshot by more than
\(\eta\lambda\). For \(0<\eta\le1/2\), applying the conditional
bound to the remainder gives
\[
  \PP(M>2\lambda)\le\PP(Q>\eta^2\lambda^2)
        +4D e^{-1/(16\eta^2)}\PP(M>\lambda).
\]
Choose \(\eta=c/\sqrt{\log(2D)}\) with \(c\) small and integrate
against \(2\lambda\,d\lambda\) to obtain \eqref{eq:mart}.

\subsection{One majorant for the squared coefficients}

Write \(I\subset[\tau_0,\tau_0+V]\). Remove the unit factor
\(e^{iu\tau_0}\) from \(J(u)\) and for \(p>y\) put
\[
 B_p(v)=\int_0^V e^{iv\xi} w(\tau_0+\xi)
             P_{y,p-}(1+i(\tau_0+\xi))\,d\xi ,
\]
where the prime at the upper cutoff is omitted. For fixed \(v\)
these are successive martingale values. The difference on inserting
\(p\) is
\[
     f(p)p^{-1/2-1/L-i\tau_0/L} B_p(v-t_p).
\]
For \(M=2^j L/V\), \(j\ge0\), consider the part with
\(M\le\log p<2M\), always retaining \(y<p\le X\).
For \(t_p\) in any interval of length \(1/V\) in this block,
\begin{equation}\label{eq:primebin}
                  \sum 1/p\ll L/(VM).
\end{equation}
Indeed, divide an interval of length \(L/V\ge1\) in \(\log p\)
into \(O(L/V)\) pieces of length at most one, and apply
\(\pi(x)\ll x/\log x\) to each.

On any interval \(I'\) of length \(1/V\), a differentiable function
\(b\) satisfies
\[
        \sup_{I'}|b|^2
              \ll V\int_{I'}(|b|^2+|b'|^2/V^2).
\]
Use the mean square to choose a starting point and integrate the
derivative. Partition the real line of values of \(v-t_p\) into
such intervals. Apply \eqref{eq:primebin} and the preceding
inequality on each. We obtain, simultaneously for every \(v\),
\begin{equation}\label{eq:envelope}
 \sum_{p\ {\rm in\ block}}\frac{|B_p(v-t_p)|^2}p
      \ll \frac LM\int_{\R}\max_{p\ {\rm in\ block}}
             (|B_p(s)|^2+|B'_p(s)|^2/V^2)\,ds .
\end{equation}
Empty blocks are discarded. The maximum uses the values just
before insertion of each prime. The maximum in the integrand now
depends only on partial products evaluated at a common argument.

Both \(B_p(s)\) and \(B'_p(s)/V\) are martingales for fixed \(s\).
Doob's \(L^2\) inequality bounds the expectation of the integral
by a constant times the sum of the terminal integrals in expectation,
including the last prime in the block. By Plancherel this is
\[
   \ll \int_0^V |w(\tau_0+\xi)|^2\,d\xi
       \prod_{y<p\le\min(X,e^{2M})}(1+1/p)
   \ll \frac1V\frac{M}{L/V}=\frac ML .
\]
Thus \eqref{eq:envelope} costs \(O(1)\) per block in expectation.
There are \(O(\log(2V))\) blocks. Take a grid of mesh at most
\(V^{-2}\) on \([-D_0,D_0]\) with \(O_{D_0}(1+V^2)\) points.
Apply \eqref{eq:mart}, adding the initial integral of modulus at
most one. This proves \eqref{eq:b2} on the grid.
The square of the maximum error between grid points for the
demodulated function is bounded by \(V^{-2}\) times the integral
of its squared derivative over the whole line. Its expectation
is \(O(1)\) by the same calculation with the terminal product to
\(X\). This proves \eqref{eq:b2}.

\subsection{Higher orders}

Use \(p\) for the moment order and \(l\) for a prime. For \(p\ge4\)
an expansion of the local factors gives
\begin{align}
 \log\EE |P_{y,X}(1+i\tau)|^p
   &=\frac{p^2}{4}\log V+
      \frac{p(p-2)}4\sum_{y<l\le X}
                 \frac{\cos(2\tau t_l)}l+O_p(1).
                    \label{eq:cos}
\end{align}
Indeed, for \(b=l^{-1/2-1/L}\), the two terms of degree two in
the average of \(|1\pm b e^{-i\tau t_l}|^p\) sum to
\(b^2(p^2+p(p-2)\cos(2\tau t_l))/4\). Replacing \(b^2\)
by \(1/l\) costs \(O_p(1)\) in total.

For \(|\tau|\asymp U\) with the stated interval restrictions,
\[
                 \sum_{y<l\le X}\frac{\cos(2\tau t_l)}l
                     \le O(1)+\log\log(4+U/L).
\]
To see this, the sum up to \(X\) is
\(\log|\zeta(1+(1+2i\tau)/L)|+O(1)\), by Chebyshev's bound on the
tail with weight \(l^{-1-1/L}\), and the same estimate on \(l\le X\). For \(U=V\le L\),
\(\zeta\) has size \(O(L/V)\) by the simple pole and the sum up
to \(y\) is \(\log(L/V)+O(1)\), since \(|\tau|t_l\ll Vt_l\)
there. For \(V=L\le U\) we have \(y=e\), and summation up to
\(2+|2\tau|/L\) with integral remainder gives the upper bound
\(O(\log(4+U/L))\) for the zeta function.

Minkowski's inequality applied to the integral of the modulus
now gives \eqref{eq:bp} for \(p\ge4\). Interpolate the norm of
the maximum between orders two and four for the middle range.
For \(p\le2\) use \eqref{eq:b2}. This proves
Proposition~\ref{prop:band}.

\subsection{The maximum under a bias}\label{sec:bias}

For small values we will need \eqref{eq:b2} under \(\Qt_r\) for
\(r\le0\). We give the modification for any fixed \(r\). Under
the frequency restrictions of \eqref{eq:bp}, with \(I\) in
the indicated band, one has
\begin{equation}\label{eq:bias}
             \||J|_*\|_{2;r}\ll_{D_0,r}
                \log(2V)(\log(4+U/L))^{C_r}.
\end{equation}
The same bound holds on any interval of \(u\) of length two,
uniformly in the centre, since a translation only changes the phase
of \(w\).

Put \(\mu_p=\Et_r f(p)\), \(a_p=p^{-1/2-1/L-i\tau/L}\).
The expectation of the product has modulus
\[
 \left|\prod_{y<p\le X}(1+\mu_pa_p)\right|
    =\exp\left(r\sum_{y<p\le X}\frac{\cos(\tau t_p)}p+O_r(1)\right)
     \ll_r (\log(4+U/L))^{C_r}.
\]
For the last bound we need both sides of the prime sum estimate.
We use the classical
prime number theorem with an absolute constant \(c>0\),
\begin{equation}\label{eq:pnt}
            \pi(v)=\operatorname{Li}(v)
                     +O(v\exp(-c\sqrt{\log v})).
\end{equation}
Put \(b=|\tau|/L\), \(v_0=\max(\log y,C\log^2(4+b))\)
with \(C\) sufficiently large. Up to \(e^{v_0}\) the part above
\(y\) costs \(O(1+\log\log(4+b))\) by Mertens. Above \(e^{v_0}\),
if this range occurs, partial summation using \eqref{eq:pnt}
replaces the sum by the integral of \(\cos(bv)\,dv/v\) from
\(v_0\) to \(L\) with error
\(O((1+b)\int_{v_0}^\infty e^{-c\sqrt v}\,dv)=O(1)\).
The integral is bounded by integration by parts since
\(b\log y\ge1\). This gives the asserted two-sided control.

Divide each factor by its expectation, including the total
deterministic expectation in the weight. The normalized factors
are
\[
      1+\frac{(f(p)-\mu_p)a_p}{1+\mu_p a_p},
 \qquad
 \Et_r\left|1+\frac{(f(p)-\mu_p)a_p}{1+\mu_p a_p}\right|^2
       \le 1+1/p+O_r(1/p^2).
\]
Use these products in the definition of \(B_p\), rescaling the
weight to size \(1/V\). The maximal and Plancherel estimates
are unchanged up to constants. In the increments use first
\((f(p)-\mu_p)a_p\) times the preceding normalized product.
The inequality \eqref{eq:mart} still holds for the centred signs,
by the exponential bound for centred variables in an interval of
length two. At the first crossing the overshoot is now at most
\(2\eta\lambda\) when \(Q\le\eta^2\lambda^2\), so use \(\eta\le1/4\).
The error from the denominator has \(L^2(\Qt_r)\)
norm, even after taking the supremum, at most
\[
  C_r \sum_{p>y}p^{-3/2}\left(\frac{\log p}{\log y}\right)^{1/2}
                      \ll_r1 .
\]
Indeed \(1/(1+\mu_pa_p)=1+O_r(1/p)\), and we can integrate
the modulus and apply the second moment bound for the preceding
product. For the grid interpolation use the derivative of the
actual normalized product integral as before. This proves
\eqref{eq:bias}.

%% file: inversion.tex
\section{From sharp sums to Euler products}\label{sec:perron}

\subsection{The cost of smoothing all the cutoffs}

Choose a nonnegative smooth function \(\rho\) of integral one
supported in \((0,1)\). Let \(h=L^{-D}\) with \(D\) a sufficiently
large fixed constant. Average the path at \(u-v/L\) against
\(\rho(v/h)\,dv/h\), defining it to be zero for negative arguments.
Write \(\St_X^*\) for this average. We give bounds also for
individual coordinates denoted by a star.

\begin{lem}\label{lem:smooth}
For any fixed \(m\ge1\) we can choose \(D\) so that under the
original probabilities
\[
  \|\sfA_X-\sfA_X^*\|_m+\|\sfC_X-\sfC_X^*\|_m+
         L\|\sfT_X-\sfT_X^*\|_m\ll_m1,
\]
where each norm includes the supremum on \([0,1]\). For fixed
\(A>0\), by increasing \(D\) we also have
\begin{equation}\label{eq:fine}
 \left\|\sup_{\substack{L^{D+2}\le x\le X\\xe^{-2h}\le t\le x}}
             |S(x)-S(t)|\right\|_m\ll_{m,A} L^{-A}.
\end{equation}
For smaller \(x\) the corresponding supremum has bounded norm,
and the contribution from intervals with \(xh<1\) is bounded
deterministically.
\end{lem}
\begin{proof}
Increase \(m\) to an even integer at least six. For real \(b_d\)
on finitely many squarefree integers,
\begin{equation}\label{eq:walsh}
   \left\|\sum_d b_d g(d)\right\|_m^2
       \le\sum_d (m-1)^{\omega(d)} b_d^2
       =\sum_d \tau_{m-1}(d)b_d^2 ,
\end{equation}
where \(\omega\) counts distinct primes and \(\tau_k\) counts
ordered factorizations into \(k\) positive factors.
Indeed the binomial theorem gives
\[
    \tfrac12\big((a+b)^m+(a-b)^m\big)
           \le (a^2+(m-1)b^2)^{m/2}.
\]
Successive coefficient ratios give
\(\binom m{2i}/\binom{m/2}i
=\prod_{j=0}^{i-1}(m-2j-1)/(2j+1)\le(m-1)^i\).
Average first over the last prime, use Minkowski at order \(m/2\),
then induct. This is the even moment form of the usual
hypercontractive inequality.

For \(1\le M\le 2X\) and an interval \(I\subset[M,2M]\) of
length at most \(b M\), \(1/M\le b\le1\), let
\(N_d=\#\{k:dk^2\in I\}\). Then \(N_d\le1+O(b\sqrt{M/d})\)
and \(N_d^2\ll N_d+b^2 M/d\). For any coefficients of modulus
at most \(M^{-1/2}\) on \(I\), real for convenience, the
squared \(L^m\) norm of the sum with \(f(n)\), or with \(g(n)\),
is bounded by
\begin{align*}
 \frac1M\sum_{d\le 2M}\mu^2(d)\tau_{m-1}(d)N_d^2
    &\ll \frac1M\sum_{n\in I}\tau_{m-1}(n)
          + b^2 \sum_{d\le 2M}\frac{\tau_{m-1}(d)}d\\
    &\ll_m b^{1/2} L^{C_m}.
\end{align*}
Use \eqref{eq:walsh} after grouping terms by the unique squarefree
part \(d\), and \(\tau_k(d)\le\tau_k(dk'^2)\). Only the
harmonic sum with coefficient \(b^2\) is extended to all \(d\).
For the last bound apply Cauchy--Schwarz,
\(\tau_k(n)^2\le\tau_{k^2}(n)\) and
\(\sum_{n\le x}\tau_k(n)/n\le(1+\log x)^k\).
The divisor inequality follows on prime powers by realizing two
lists of multiplicities of the same total as the row and column
sums of a nonnegative integral \(k\) by \(k\) matrix.

For fixed such coefficients, in a dyadic block \(M\le n<2M\)
with \(M\) a power of two, subdivide into consecutive blocks of
\(2^{-j}M\) integers. The norm of the largest absolute block sum
at that scale is \(O_m(2^{-j(1/4-1/m)}L^{C_m})\).
An interval of at most \(bM\) integers is a disjoint union of
at most two blocks per scale of size at most \(bM\). Summing the
geometric series bounds the norm of the maximum over such
intervals by \(O_m(b^{1/4-1/m}L^{C_m})\).

A multiplicative interval \((xe^{-h},x]\), \(1\le x\le X\),
either has boundedly many integers, or intersects at most two such
dyadic blocks in \(O(hM)\) integers in each. For the latter use
the bound just proved, with weights \(1/\sqrt n\) or
\(1/\sqrt M\), and sum over \(O(L)\) starting blocks. For the
coordinate \(C\) there is also a change of normalization of
size \(O(h)|C(x)|\), up to a bounded multiple of the interval
sum. The same bound with \(b=1\), summed over the dyadic blocks,
gives \(\|\sup_{x\le X}|C(x)|\|_m\ll_m L^{C_m+1}\) for \(x\ge1\).
For \(xh\ge1\) the bound for the weighted interval sums,
also with \(2h\) in place of \(h\), is
\(O_m(h^{1/4-1/m}L^{C_m+1})\). For \(xh<1\) there are at most
three terms. Taking \(D\) large proves all the claims, including
the possible loss of the initial term at 1.
\end{proof}

\subsection{The three integrals}

Put \(\wh\rho(w)=\int_0^1e^{-wv}\rho(v)\,dv\), and denote the
kernels in \eqref{eq:kernels} by \(D_{X,i}(z)\), \(i=A,C,T\),
respectively. For \(z=1+i\tau\), the smoothed coordinate \(i\)
equals
\begin{equation}\label{eq:perron}
 \frac1{2\pi}\int_{\R} e^{uz} P_{1,X}(z)\,
               D_{X,i}(z)\wh\rho(hz/L)\,d\tau .
\end{equation}
Indeed, for \(A\) use the finite Dirichlet polynomial of the
squarefree integers with primes up to \(X\). For \(C,T\) add
all multiples by squares \(k^2\), giving
\(\zeta(1+2z/L)\). These Dirichlet series converge absolutely
on this line for each fixed \(X\), and below \(X\) and at \(X\)
their coefficients give the required sums. The inverse transform
of \(1/(z+L/2)\) is \(e^{-Lu/2}\one_{u>0}\), supplying the factor
\(\sqrt{n/X^u}\) on the coefficient \(f(n)/\sqrt n\) in \(C\).
The other inverse kernel is the step function. Averaging removes
all endpoint ambiguities and makes the integrals absolutely
convergent.

On \(U\le|\tau|\le2U\), \(U\ge1\), put \(V=\min(U,L)\) and
\(j(A)=j(C)=1\), \(j(T)=2\). We have
\begin{equation}\label{eq:weightbound}
 |D_{X,i}(z)\wh\rho(hz/L)|
     \ll_N \frac{\log(4+U/L)}{U V^{j(i)-1}}
                    (1+hU/L)^{-N}
\end{equation}
for each fixed \(N\). Use the zeta bounds from
Section~\ref{sec:band} and integrate the smooth transform by
parts. For \(1+|\tau|\le L^{1/2}\),
\begin{equation}\label{eq:compactD}
    D_{X,i}(z)\wh\rho(hz/L)=z^{-j(i)}+O(1/L)
\end{equation}
by the expansion at the pole. Both estimates hold for large \(X\).

\subsection{The gain on each band}

Fix \(r>-1/2\), using only the coordinates of \eqref{eq:paths}.
Set \(q=r\) if \(r>0\) and \(q=(2r+1)/3\) if \(r\le0\).
The portion of \eqref{eq:perron} on \(U\le|\tau|\le2U\) divided
by \(F\) will be denoted by \(Z_{X,U}(u)\), for a single coordinate.
We claim that for some \(\delta>0\) depending on \(r\),
\begin{equation}\label{eq:decay}
   \left\|\sup_{|u|\le D_0}|Z_{X,U}(u)|\right\|_{q;r}
        \ll_{D_0,r,N} V^{-\delta}
         (\log(4+U/L))^{C_r}(1+hU/L)^{-N}.
\end{equation}
Here the integral defines the function also for \(u>1\).
The estimate holds on any subinterval of the band.

Separate the primes at \(y=\exp(L/V)\). For \(U\le L\),
Lemma~\ref{lem:prod} bounds the \(q\)-norm under \(\Qt_r\) of
\(\sup_{\tau}|R_{1,y}(z)|\) over the band by \(O_{q,r}(1)\).
For \(U>L\) the same follows directly since \(y=e\).
Condition on these primes, putting their ratio into the weight
and extracting its supremum. For \(U>L\) divide the band into
\(O(U/V)\) intervals of length at most \(V\). On either band
use Proposition~\ref{prop:band} for the numerator on primes
above \(y\) under their original law. Each interval comes with a
factor \(V/U\) by \eqref{eq:weightbound} and the normalization of
\(w\). Add the intervals by Minkowski at order \(\max(2,r)\)
\emph{before} any use of a lower moment.

For \(r>0\) the division by \(P_{y,X}(0)\) under \(\Qt_r\)
at order \(r\) is exactly division of the norm under \(\PP\) by
\(\|P_{y,X}(0)\|_r\asymp_r V^{(r-1)/2}\), by \eqref{eq:mertens}.
Apart from logarithms and the smoothing factor, the bound is
\[
                 V^{d(r)-(r-1)/2-(j(i)-1)}.
\]
For \(r>1\) we have \(d(r)<(r-1)/2\). On \([2,4]\) the gap is
\((r^2-5r+8)/(2r)>0\). For \(0<r\le1\) we use only \(j=2\),
giving exponent \(-(1+r)/2\).
For \(-1/2<r\le0\) work under \(\Qt_r\) on the larger primes
as well. Use \eqref{eq:bias} in place of \eqref{eq:b2} and sum
the intervals at order two before dividing. Put
\(a=2q/(2-q)\), so \(1/q=1/2+1/a\).
By \eqref{eq:mertens},
\begin{equation}\label{eq:negpower}
    \|P_{y,X}(0)^{-1}\|_{a;r}
      =\left(\frac{\EE P_{y,X}(0)^{r-a}}
                     {\EE P_{y,X}(0)^r}\right)^{1/a}
       \ll_r V^{(1+a)/2-r}.
\end{equation}
H\"older's inequality and the extra \(1/V\) give exponent
\(a/2-(r+1/2)<0\), since \(q\le1/3\) and
\(a/2=q/(2-q)<r+1/2\).
The factor
\(e^u\) is bounded on the indicated interval. Absorbing the
logarithm of \(2V\) in a fraction of each gain proves
\eqref{eq:decay}.

Summing \eqref{eq:decay} on dyadic bands beginning at \(M\),
\(1\le M\le L\), gives a bound \(O_{D_0,r}(M^{-\delta'})\)
for a possibly smaller \(\delta'>0\). Indeed for \(U>L\) the
sum of the logarithmic and smoothing factors costs only a power
of \(\log L\) since \(h=L^{-D}\). Use \(q\)-th powers throughout
when \(q<1\).

%% file: limits.tex
\section{Convergence and removal of the small primes}\label{sec:limits}

We prove the convergence assertions of Theorem~\ref{th:ratio}.
Keep \(r,q\) as in Section~\ref{sec:perron}. For \(1\le M\le L\)
define the vector \(H_{X,M}\) by giving its coordinate \(i\) as
\[
           \frac1{2\pi}\int_{-M}^M e^{uz} R_X(z)
                                           \frac{d\tau}{z^{j(i)}}.
\]
Use \(H_{\infty,M}\) for the corresponding integral with \(G_r(z)\).
These functions are real on the real axis in \(u\).

\subsection{Approximation in the original range of times}

For fixed \(M\), Proposition~\ref{prop:compact} gives joint
convergence in law of \(H_{X,M}\) under \(\Qt_r\) to \(H_{\infty,M}\)
in the uniform norm on compact intervals, together with all prime
statistics in that proposition. All fixed positive moments of
the norms of \(H_{X,M}\) on these intervals are bounded by
Lemma~\ref{lem:prod}. By \eqref{eq:compactD} the same limit
holds with the exact smoothed kernels there. Passing
\eqref{eq:decay} to the limit at fixed \(U\) bounds the
\(q\)-norm of the supremum of each limiting band on any compact
interval by \(O(U^{-\delta})\). Thus the series of dyadic bands
converges almost surely locally uniformly and in \(q\)-th mean
in the local supremum norms, using the power \(\min(q,1)\)
for summability. This proves existence and continuity in
\eqref{eq:K}. For \(r>1\) differentiation of the truncated formula
for \(j=2\) gives that for \(j=1\), hence \(K_{r,2}'=K_{r,1}\).

We record also a quantitative form of the approximation. There exist
\(\eta,c>0\), depending on \(r\), such that
\begin{equation}\label{eq:trunc}
   \left\|\St_X/F-H_{X,M}\right\|_{q;r}
        \ll_r M^{-c}+L^{-c}\qquad (1\le M\le L^\eta).
\end{equation}
For \(r>0\), by Lemma~\ref{lem:smooth} and \eqref{eq:mertens},
the error on passing to \(\St_X^*/F\) in coordinate \(i\) is
\(\ll_r L^{1-j(i)-(r-1)/2}\) in this norm. For \(r\le0\) the
\(L^2(\Qt_r)\) norm of \(\sfT_X-\sfT_X^*\) is \(O_r(L^{-1})\).
Indeed the intervals with \(xh<1\) give this deterministically,
and on the others the proof of Lemma~\ref{lem:smooth} gives an
arbitrary power saving at order four under \(\PP\) by choosing
\(D\) sufficiently large. This absorbs the cost of the density,
whose \(L^2(\PP)\) norm is \(O_r(L^{r^2/2})\).
Now use H\"older with \eqref{eq:negpower} for the whole product
to obtain a negative power of \(L\) for the error after division. Next use the dyadic
tail bound following \eqref{eq:decay}. For the retained frequencies
we replace the kernels using \eqref{eq:compactD}. For clarity,
the following estimate holds for every subset product \(R\)
in Lemma~\ref{lem:prod} and \(M\ge1\),
\begin{equation}\label{eq:suppoly}
       \left\|\sup_{|\tau|\le M}|R(1+i\tau)|\right\|_{s;r}
                   \ll_{s,r}(2+M)^{C_{s,r}}\qquad(s>0).
\end{equation}
Indeed the pointwise proof of \eqref{eq:poly} is unchanged on
\(0\le\Re z\le2\). Apply the submean inequality on discs of
radius \(1/2\) and integrate on the strip to bound the
supremum to the power \(s\). Thus the cost of the kernel
replacement is \(O_r((2+M)^{C_r}/L)\) in \eqref{eq:trunc}.
Take \(\eta<1/2\) sufficiently small.

These estimates hold on \([-D_0,1]\) as well, extending the sums
by zero on negative times. Taking \(X\to\infty\) followed by
\(M\to\infty\) through powers of two gives the joint convergence
in Theorem~\ref{th:ratio}, including \eqref{eq:lates} when
desired. It proves vanishing of the limits on negative times
and hence at zero by continuity. For \(r>0\) the approximation
in \(r\)-th mean by the fixed-\(M\) functions, whose higher moments
are bounded, gives uniform integrability at order \(r\).
For example, split the event of norm greater than \(T\) according
as the error exceeds half the norm or the approximant does,
then take \(X\to\infty\), \(T\to\infty\) and finally \(M\to\infty\).
By \eqref{eq:idea} with the homogeneous function in place
of the signed power this proves \eqref{eq:homo}. Such a function
is bounded in modulus by a constant times the \(r\)-th power of
the norm, by continuity at the origin.

\subsection{An approximation independent of an initial set of primes}

\begin{prop}\label{prop:recent}
For \(1\le V\le L\) put \(w_V=\exp(L/V)\). For some
\(\beta,c>0\) depending on \(r\), the vector \(\Sh_{X,V}\) with
coordinates
\begin{equation}\label{eq:recent}
        \frac1{2\pi}\int_{-V^\beta}^{V^\beta}
                 e^{uz} R_{w_V,X}(z)\,\frac{d\tau}{z^{j(i)}}
\end{equation}
satisfies
\[
            \|\St_X/F-\Sh_{X,V}\|_{q;r}\ll_r V^{-c}.
\]
It depends only on the primes \(w_V<p\le X\).
\end{prop}
\begin{proof}
Use \(M=V^\beta\) with \(\beta\le\eta\) in \eqref{eq:trunc}.
For all large \(V\) and \(\beta<1/2\), the proof of
\eqref{eq:tiny}, using a derivative supremum, gives
\[
 \left\|\sup_{|\tau|\le M}|R_{1,w_V}(z)-1|\right\|_{q;r}
                       \ll_r (1+M)/V.
\]
Multiply this by the independent supremum of the remaining ratio in
\eqref{eq:suppoly} and by \(O(1+M)\) to bound the difference of the
integrals. Take \(\beta\) sufficiently small depending only on \(r\).
For bounded \(V\) use the compact bounds. All estimates are in
the supremum norm, proving the proposition.
\end{proof}

We will use \(V=\sqrt L\) for the level probabilities. The error
then saves a power of \(L\), which is important since the local
probabilities under \(\Qt_r\) will be of order \(1/\sqrt\ell\).
For the sign statistics \(V\) will instead be the exponential of
a separation in \(\log\log x\).

%% file: support.tex
\section{Prescribing values by translating the noise}\label{sec:support}

A positive first moment would not by itself prove the occurrence
of both signs. Moreover for the original law we have only used a
moment below one of the limiting ratio. We work directly with the
inverse transform.

\subsection{The profile cannot vanish on an initial interval}

Fix \(r\) and an available \(j\). Almost surely \(K_{r,j}\) is
not identically zero on any interval \([0,a]\), \(a>0\).
To prove this, first note that almost surely, for a deterministic
\(C_r\) and a finite random constant,
\begin{equation}\label{eq:gpoly}
                 |G_r(z)|\ll (1+|z|)^{C_r}
                                    \qquad(\Re z\ge1).
\end{equation}
For \(\Re z\ge0\), integrating \(\min(2,|z|t)\) against
\(dt/t\) bounds the drift and the variance of the real part of
the Gaussian integral in \eqref{eq:G} by \(O_r(\log(2+|z|))\).
Thus the second moment has polynomial growth. Integrate the
squared modulus over that half-plane with a sufficiently high
inverse polynomial weight and use the submean inequality on
discs of radius \(1/2\) to obtain \eqref{eq:gpoly}.
Also, almost surely,
\begin{equation}\label{eq:real}
                     \log G_r(2^k)=O_r(k)
                         \quad\text{for all sufficiently large }k,
\end{equation}
by the same drift and variance estimates and the Gaussian tail.

Choose an integer \(n>C_r+4\), \(n>2\). The inverse
\(P_n\) defined as in \eqref{eq:K} with \(j=n\) exists absolutely
and is bounded by a random constant times \(e^u\).
Closing the line to the right by semicircles proves \(P_n(u)=0\)
for \(u\le0\), by \eqref{eq:gpoly}. For real \(b>1\), integrating
first in \(u\) and closing to the right again gives
\[
  \int_0^\infty e^{-bu}P_n(u)\,du
    =\frac1{2\pi}\int_{\R}\frac{G_r(1+i\tau)}
                  {(1+i\tau)^n(b-1-i\tau)}\,d\tau
    =G_r(b)/b^n .
\]
In distributions \(P_n^{(n-j)}=K_{r,j}\), by differentiation
before passing to the locally uniform limits. Thus \(P_n\) is
the repeated integral of \(K_{r,j}\) from zero, the integration
constants being fixed by vanishing on negative arguments.
If \(K_{r,j}\) vanished on \([0,a]\), so would \(P_n\), and the
last integral on the left would be \(O(e^{-(b-1)a}/(b-1))\).
This contradicts \eqref{eq:real}.

The available functions, restricted to any \((0,a)\), are almost
surely linearly independent modulo constants. Indeed a constant
linear combination must vanish by continuity at zero. For two
functions use \(K_{r,2}'=K_{r,1}\). A nontrivial relation would
give either a zero function or a homogeneous first order linear
differential equation for \(K_{r,2}\) with zero initial condition.

\subsection{A triangular family of translations}

Let \(q\) be a real smooth function supported on a compact subset of
\((0,1)\) with integral zero. Translate the white noise \(dB(t)\) by
\(\sqrt t\, q(t)\,dt\). For any fixed \(q\) this gives an equivalent
probability law by the Gaussian shift formula. Concretely, the
density is
\(\exp(\int\sqrt t q(t)\,dB(t)-\tfrac12\int t q(t)^2\,dt)\).
It follows by resolving the noise along this one \(L^2\) direction.
The multiplier on \(G_r(z)\) is
\(\exp(\int e^{-zt}q(t)\,dt)\). Accordingly the translation acts by
\begin{equation}\label{eq:trans}
          K_{r,j}\longmapsto
           K_{r,j}+\sum_{k\ge1}\frac{q^{*k}*K_{r,j}}{k!},
\end{equation}
where convolution is on the real line with zero extension on
negative times. Indeed one can first apply the multiplier to
the absolutely convergent inverse defining \(P_n\). The series
can be integrated there term by term since \(q\) is integrable
and supported on positive times. On each bounded time interval
only finitely many terms survive. Differentiating in distributions
gives \eqref{eq:trans}. This proof applies for almost every noise
at each fixed choice of the translation parameters below.

Take \(0<u_1<\cdots<u_m\le1\) and let \(d\) denote the number of
available functions, one or two. Choose \(\delta>0\) smaller than
\(u_1/3\) and than half of every consecutive gap. In each
\((u_i-\delta,u_i)\) take \(d\) zero-integral test functions
\(q_{i,k}\), \(1\le k\le d\). Translate with
\(q=\sum_{i,k} a_{i,k} q_{i,k}\). At time \(u_i\) the resulting
vector is a polynomial in the groups of parameters up to \(i\).
The terms involving group \(i\) are precisely
\begin{equation}\label{eq:matrix}
          M_i a_i,\qquad
          (M_i)_{j,k}=\int q_{i,k}(t)K_{r,j}(u_i-t)\,dt ,
\end{equation}
since a point of its support plus a point of any of the supports
exceeds \(u_i\). All the matrices are unchanged by translation,
since only values on \([0,\delta]\) occur in their definition.

Almost surely there is a choice from a fixed countable list of
families of test functions for which all \(M_i\) are invertible.
Indeed the zero-integral tests separate continuous functions
modulo constants. By the independence just proved, their image
in \(\R^d\) under the integrals in \eqref{eq:matrix} has full
span. Approximating in \(L^1\) from a countable dense list
preserves a nonzero determinant.

For one fixed family restrict to the event of invertibility.
By \eqref{eq:trans} this event is invariant modulo null sets under
every fixed translation from the family. Average over an
independent parameter vector with a strictly positive Lebesgue
density on \(\R^{md}\). The translated law restricted to the event
is equivalent to the original law there, by equivalence for each
parameter and Fubini's theorem. For almost every noise on the event,
the resulting value vector as a function of the parameters agrees
almost everywhere with a triangular polynomial map having invertible
constant diagonal blocks \(M_i\). This is a bijection with polynomial
inverse and constant nonzero Jacobian. Thus on each such event of
positive probability the law of the value vector is equivalent to
Lebesgue measure. The countable union proves the final assertion
of Theorem~\ref{th:ratio}.

%% file: small.tex
\section{How small can the conditional variance be?}\label{sec:small}

To study small values we need information that convergence in
distribution alone does not give. We show the following estimate
for the exact sharp sums. Here \(r\) is the order of the change of
measure and can be negative.

\begin{prop}\label{prop:small}
Fix \(-1/2<r\le0\) and \(A>0\). Then
\begin{equation}\label{eq:sb}
    \Qt_r\left(\left|\frac{2S(X)}{L F}\right|\le t\right)
                       \ll_{r,A} t,\qquad L^{-A}\le t\le1 .
\end{equation}
In particular \(\PP(|K_{r,2}(1)|\le t)\ll_r t\) for \(0<t\le1\).
\end{prop}

Choose \(y=X^{2/3}\). Given the primes up to \(y\),
\begin{equation}\label{eq:linear}
 S(X)=a+\sum_{y<p\le X}\frac{f(p)}{\sqrt p}S(X/p),\qquad
 V=\sum_{y<p\le X}\frac{S(X/p)^2}{pL^2 F_y^2},
\end{equation}
where \(a\) is fixed under the conditioning. In fact no integer
up to \(X\) can be divisible by two primes above \(y\), even
allowing repetitions. It is the small tail of \(V\) that
requires an argument.

\subsection{A positive integral}

\begin{lem}\label{lem:sv}
For all fixed \(A,P>0\),
\[
                 \Qt_r(V^{1/2}\le t)\ll_{r,A,P} t^P,
                             \qquad L^{-A}\le t\le1 .
\]
\end{lem}
\begin{proof}
Use first the continuous energy
\[
             I=\int_0^{1/3}\left|\frac{2S(X^u)}{L F_y}\right|^2\,du.
\]
We prove the bound for \(I^{1/2}\). In \eqref{eq:perron} take
coordinate \(T\), use \(P_{1,y}\) in place of \(P_{1,X}\) and
divide by \(F_y\). Call the resulting function of \(u\) \(J(u)\),
defined for all real \(u\) and zero for \(u<0\). Use any sufficiently
large fixed \(D\) in the smoothing. On \([0,1/3]\) the function
is the inner average of \(2S(X^u)/(L F_y)\), since \(X^{1/3}<y\).
In particular \(\int_0^{1/3}|J|^2\le I\).

For \(q=(2r+1)/3\) we have
\begin{equation}\label{eq:unitJ}
               \left\|\sup_{v\le u\le v+1} |J(u)|\right\|_{q;r}
                                 \ll_r e^v\qquad(v\ge0).
\end{equation}
To verify it repeat the proof of \eqref{eq:decay} with the split at \(\min(y,\exp(L/V'))\), \(V'=\min(U,L)\).
For \(V'\ge2\) the proof applies verbatim with the last prime
block stopped at \(y\). The estimates for the expected product
and the inverse lose at most a constant by Mertens since
\(\log y=2L/3\). The bounded frequencies are covered by
Lemma~\ref{lem:prod}. Removing \(e^u\), translation of the unit
interval only changes the deterministic phase in the integrals,
so the constants are independent of \(v\). Summing the bands gives
\eqref{eq:unitJ}. Consequently, for real \(b\ge2\),
\begin{equation}\label{eq:Jtail}
      \left\|\int_{1/3}^\infty e^{-bu}|J(u)|\,du\right\|_{q;r}
                                    \ll_r e^{-b/3}.
\end{equation}
Here we use the supremum on each unit interval starting at \(1/3\)
and sum the \(q\)-th powers.

The full Laplace integral is strictly positive. For \(2\le b\le L\) it satisfies
\[
    \int_0^\infty e^{-bu} J(u)\,du
       =\frac{2\zeta(1+2b/L)}{Lb}\wh\rho(hb/L)R_{1,y}(b)
       \gg b^{-2}R_{1,y}(b).
\]
This follows directly by integrating the smoothed sum over
all squarefree \(d\) with primes up to \(y\) and their multiples
by squares. For every fixed \(m>0\),
\begin{equation}\label{eq:realmom}
                      \Et_r R_{1,y}(b)^{-m}\ll_{m,r} b^{C_{m,r}} .
\end{equation}
Indeed, for \(b>0\) both real factors in each ratio are at least
\(1-p^{-1/2}\). The expansion of Lemma~\ref{lem:prod} with
a negative power bounds the local expectation by
\(1+O_{m,r}(\min(bt_p,1)/p)\).

Take \(b=C(1+\log(1/t))\), at most \(L\) for large \(X\) in
the given range. If \(I^{1/2}\le t\), the absolute integral up
to \(1/3\) is at most \(t\) by Cauchy--Schwarz. Therefore
either the integral in \eqref{eq:Jtail} exceeds \(t\), or
\(R_{1,y}(b)\ll b^2 t\).
The first probability is \(O_{r,P}(t^P)\) by Markov's inequality
with \(C\) sufficiently large in terms of \(r,P\).
The second has the same bound by \eqref{eq:realmom} with
\(m>P\), since a fixed power of \(1+\log(1/t)\) is absorbed
by \(t^{m-P}\). This proves the continuous estimate.

\subsection{Returning to the primes}

We give details of the discretization because a fixed mesh
independent of the requested power of \(L\) would give insufficient
accuracy. For arbitrary fixed \(K>0\) we claim that outside an
event of \(\Qt_r\)-probability \(O_{K,r}(L^{-K})\),
\begin{equation}\label{eq:discretize}
                             I\ll V+L^{-K}.
\end{equation}
First choose \(B\) large so that \(F_y\ge L^{-B}\) outside an
event of this size, by \eqref{eq:mertens} and Markov's inequality.
By the proof of \eqref{eq:fine}, choosing another large constant
\(D'\) and \(h'=L^{-D'}\), we have simultaneously
\[
    |S(s)-S(t')|\le L^{-K-B-1}
       \quad\text{for }\ L^{D'+2}\le s\le X,\quad
                               se^{-2h'}\le t'\le s
\]
outside another such event. Indeed the fourth moment of the
supremum can be made smaller than any prescribed inverse power
of \(L\) under \(\PP\), and Cauchy--Schwarz pays only
\(O_r(L^{r^2/2})\) in changing the probability of an event.

Use \(s=X^u\), \(du=ds/(Ls)\). Up to
\(M=\lceil L^{D'+2}\rceil\), take the intervals
\([n,n+1)\), \(1\le n<M\), on which \(S\) is constant.
Partition \([M,X^{1/3}]\) into intervals of logarithmic lengths
between \(h'\) and \(2h'\). Endpoints at the last interval can
be discarded in the integral. For any one of these intervals
\(I'\), including the early ones, \eqref{eq:pnt} gives
\[
       \sum_{\substack{y<p\le X\\ X/p\in I'}}\frac1p
                    \asymp \int_{I'}\frac{ds}{Ls}.
\]
Indeed the logarithms of the primes are between \(2L/3\) and
\(L\), and the relative lengths are bounded below by an inverse
power of \(L\). The estimate holds with either convention for
including endpoints. On each later interval the oscillation of
\(2S(s)/(LF_y)\) is \(O(L^{-K-2})\) on the good event.
Compare the square at any point to twice its value at a prime
sample plus twice the squared oscillation, and average with the
prime weights. Summing proves \eqref{eq:discretize}.
Now choose \(K>\max(2A,AP)+2\) and use the continuous bound at
a fixed multiple of \(t\), using the trivial bound for \(t\)
bounded away from zero. This proves Lemma~\ref{lem:sv}.
\end{proof}

\subsection{Concentration for the exact sum}

We finish Proposition~\ref{prop:small}. Keep the laws on primes
up to \(y\) fixed at \(\Qt_r\), and use on the larger primes
either \(\Qt_r\) or \(\Qt_{r+2}\), independently of the first
group. Under either law the conditional variance of
\(2S(X)/(L F_y)\) is comparable to \(V\) for \(X\) large.
Its largest centred summand is
\(O(X^{-1/6}/(L F_y))\) by \(|S(x)|\le2\sqrt x\) and \(p>y\).
Outside the event \(F_y<L^{-B}\) or \(V^{1/2}<L^{-A-1}\),
of probability \(O_{r,A}(L^{-A-1})\) for suitable \(B\),
the Berry--Esseen inequality bounds the conditional probability of
any interval of length \(2s\) by
\[
            O_{r,A}\big((s+X^{-1/6} L^B)/\sqrt V\big).
\]
Indeed, the sum of the third absolute central moments is at most
the largest bound times the sum of the variances. By
Lemma~\ref{lem:sv} the truncated expectation of \(1/\sqrt V\)
on this good event is bounded, using \(P=2\) and \(A+1\)
in that lemma. It follows that
\begin{equation}\label{eq:fixedscale}
              \PP_{\rm mixed}(|2S(X)/(L F_y)|\le s)\ll_{r,A} s
                                 \qquad(s\ge L^{-A})
\end{equation}
under either of the two laws just specified.

Put \(Z=F/F_y\). On \(Z\le1\) use \eqref{eq:fixedscale}
directly with \(s=t\). On \(2^k<Z\le2^{k+1}\) for \(k\ge0\),
bound the indicator by \(2^{-2k}Z^2\) and use
\(s=2^{k+1}t\). The weight changes the tilt on the last
primes from \(r\) to \(r+2\), with normalization
\(\Et_r Z^2\ll_r1\) by Mertens. Thus this part costs
\(O_{r,A}(2^{-k}t)\). Summation proves \eqref{eq:sb}.
The assertion for \(K_{r,2}(1)\) follows by weak convergence
with \(A=1\) and the absence of atoms.

%% file: levels.tex
\section{A local calculation under the changed law}\label{sec:levels}

We prove \eqref{eq:vague}. The exponential change of measure
and the local calculation that produces a Gaussian prefactor are
familiar in precise deviations. For a general scalar setting see
F\'eray, M\'eliot and Nikeghbali
\cite[Theorem 4.3, Remark 4.4 and Lemma 4.7]{FMN}.
Here we give the local argument directly, retaining the whole
path in the test function.

Fix \(r>0\). Put \(w=\exp(\sqrt L)\)
and \(H=\Sh_{X,\sqrt L}\). The approximation of
Proposition~\ref{prop:recent} gives
\begin{equation}\label{eq:markov}
              \EE\|\St_X-FH\|^r
                 =\EE F^r\,\Et_r\|\St_X/F-H\|^r
                 \ll_r L^{a(r)-c}
\end{equation}
for some \(c>0\). The identity uses the change of measure on
the entire product. At the level \(m_X=e^b L^{r-1/2}\), for
each fixed \(\eta>0\) the probability that the difference exceeds
\(\eta m_X\), multiplied by the factor on the left of
\eqref{eq:vague}, is \(O_{r,D,\eta}(\sqrt\ell L^{-c})=o(1)\).
This is uniform in the indicated window of \(b\).

\subsection{The initial primes}

It suffices first to use \(FH\) in place of \(\St_X\).
Let \(x=\log F-(r-1/2)\ell-b\). Changing measure and simplifying
the powers of \(L\) gives the scaled expectation as
\begin{equation}\label{eq:ll}
  \frac{\EE F^r}{L^{a(r)}}\sqrt{2\pi\ell}\,e^{b^2/(2\ell)}
        \Et_r\left[e^{-rx}\Psi(e^x H)\right].
\end{equation}
The two terms
\(D_{1,w}\) and \(D_{w,X}\) of the centred log product have
variances \(\ell/2+O_r(1)\). Under \(\Qt_r\) the first is
independent of \((D_{w,X},H)\). By Proposition~\ref{prop:compact}
and the approximation of Section~\ref{sec:limits},
\[
           (D_{w,X}/\sqrt\ell,H)\ \clt\ (N_2,\kt_r)
\]
with \(N_2\) normal of variance \(1/2\), independent of \(\kt_r\).
Also the norms of \(H\) to the power \(r\) are uniformly integrable,
by Theorem~\ref{th:ratio} and Proposition~\ref{prop:recent}.

By the Berry--Esseen inequality for independent centred summands,
the distribution function of \(D_{1,w}\) differs from its normal
approximation with matching variance by \(O_r(\ell^{-3/2})\).
Indeed the sum of absolute centred third moments is bounded by the
calculation preceding Proposition~\ref{prop:compact}. In particular
the conditional probability for \(x\) to lie in any interval of
length one is \(O_r(1/\sqrt\ell)\).

Pass to any subsequence with \(b/\sqrt\ell\to b_0\).
For a fixed bounded interval \(I\), condition on all the primes
above \(w\). Uniformly for \(z'=D_{w,X}/\sqrt\ell\) in compact sets,
\begin{equation}\label{eq:gauss}
   \sqrt{2\pi\ell}\,e^{b^2/(2\ell)}
        \Qt_r(x\in I\mid f(p),\,w<p\le X)
      = |I|\sqrt2\,e^{b_0^2/2-(b_0-z')^2}+o(1).
\end{equation}
The bounded difference between the mean and
\((r-1/2)\ell\) disappears on division by \(\sqrt\ell\). Integrating
the multiplier in \eqref{eq:gauss} against the law of \(N_2\)
gives one. Thus on every fixed bounded interval of \(x\) the
joint law of \((x,H)\), multiplied by
\(\sqrt{2\pi\ell}\,e^{b^2/(2\ell)}\), tends weakly to
\(dx\) times the law of \(\kt_r\). To see the assertion for
general bounded continuous tests there, first multiply interval
indicators by bounded continuous functions of \(H\). The scaled
marginals in \(H\) are bounded by a constant times its original
law under \(\Qt_r\), by the conditional interval bound. They are
therefore tight. Approximation on compact sets by subdivision of
the interval proves the claim.

\subsection{Removing both truncations}

Suppose \(\Psi(v)=0\) when \(\|v\|<\eta\). Conditional on the
larger primes, the integrand in \eqref{eq:ll} is zero unless
\(x\ge\log(\eta/\|H\|)\), and is identically zero for \(H=0\).
Sum the conditional unit interval bound starting at this cutoff,
including the weight \(e^{-rx}\). After multiplication by
\(\sqrt{2\pi\ell}\,e^{b^2/(2\ell)}\) the result is at most
\[
           C_{r,D}\|\Psi\|_\infty\,\eta^{-r}\|H\|^r .
\]
For \(x<-T\) this bound comes with the extra restriction
\(\|H\|>\eta e^T\). For \(x>T\) one may instead start at \(T\),
giving \(O_{r,D}(\|\Psi\|_\infty e^{-rT})\).
Uniform integrability therefore allows \(T\to\infty\). Apply
\eqref{eq:mertens} and put \(t=e^x\) in the limit to obtain
\eqref{eq:vague} for \(FH\). The subsequence argument gives
uniformity for the whole window.

Finally the measure on the right of \eqref{eq:vague} has mass
\(\alpha(r)\eta^{-r}\EE\|\kt_r\|^r/r<\infty\) outside the open ball
of radius \(\eta\) and gives no mass to its sphere. By continuous
radial cutoffs, the scaled laws for \(FH/m_X\) restricted to this
exterior converge weakly there. To pass to \(\St_X/m_X\) one can
apply \eqref{eq:markov} and the closed-set upper bound to closed
neighbourhoods of sets bounded away from zero, then let the
neighbourhood radius decrease to zero. The open-set lower bound
follows by using points a positive distance inside the open set.
These arguments apply on the separable space described after
\eqref{eq:paths}, enlarged by the supports of the approximants
along the sequence. This proves \eqref{eq:vague}, including the
boundary assertion.

Taking positive parts of the signed final coordinates to power
\(r\) in \eqref{eq:homo} proves \eqref{eq:moment}. For
\eqref{eq:level} use the corresponding open half-space in
\eqref{eq:vague}. On a ray the integral of the indicator is
\((\sigma K_{r,j}(1))_+^r/r\), and the boundary has zero measure.
The positivity proved in Section~\ref{sec:support} turns both
limits into the equivalents of Theorem~\ref{th:scalar}.

\subsection{The lower side and the central local limit}

We prove Theorem~\ref{th:small}. Take \(-1/2<r\le0\) and
use \(x,w\) as in \eqref{eq:ll}. Write
\(U=2S(X)/(LF)\), \(U_0=\Sh_{X,\sqrt L}(1)\) and
\(K=K_{r,2}(1)\). For \(r<0\) take the event
\[
             \mathcal A(x,U)=\{0<\sigma U\le e^{-x}\},
\]
and for \(r=0\) take
\[
             \mathcal A(x,U)=
                     \{\sigma U>0,\ x+\log|U|\in I\}.
\]
In each case \eqref{eq:ll} with \(\one_{\mathcal A(x,U)}\)
replacing \(\Psi(e^xH)\) is exactly the left-hand probability in
Theorem~\ref{th:small} multiplied by
\(\sqrt{2\pi\ell}\,e^{rb+b^2/(2\ell)}L^{r^2/2}\).

On bounded intervals of \(x\) the same calculation as in
\eqref{eq:gauss} gives convergence of the scaled joint laws
of \((x,U_0)\) to the product of Lebesgue measure and the law
of \(K\). The calculation there uses only the central limit
theorem of Proposition~\ref{prop:compact}, the bound on unit
intervals and the removal of the small primes. In particular
it holds also at the present \(r\). Since for some \(c>0\),
\begin{equation}\label{eq:closeU}
            \Et_r |U-U_0|^q\ll_r L^{-c},\qquad q=(2r+1)/3>0,
\end{equation}
we may replace \(U_0\) by \(U\) in this weak convergence.
The boundary of each event has limiting measure zero by
Theorem~\ref{th:ratio}. We now justify removing the restriction to
bounded intervals, retaining the factor \(\sqrt\ell\).

On \(k\le x<k+1\), \(k\ge0\), either event requires
\(|U|\le C_I e^{-k}\), where \(C_I=1\) for the first event.
For \(k\le\epsilon\ell\), use the conditional unit interval
bound with \(U_0\) and \eqref{eq:closeU}. This yields
\begin{align*}
 \sqrt\ell\,\Qt_r(k\le x<k+1,\mathcal A(x,U))
 &\ll \Qt_r(|U_0|\le 2C_I e^{-k})+
                         \sqrt\ell L^{-c}e^{qk}\\
 &\ll e^{-k}+\sqrt\ell L^{-c}e^{qk}
\end{align*}
by a second application of \eqref{eq:closeU} and
Proposition~\ref{prop:small}. Multiply by \(O(e^{|r|k})\)
for the weight in \eqref{eq:ll}. The error sums to \(o(1)\)
for sufficiently small fixed \(\epsilon>0\), and the main
bound is summable. For
\(\epsilon\ell<k\le B\ell\), \(B\) any fixed large constant,
Proposition~\ref{prop:small} with \(A=B+2\) gives directly
\(O(\sqrt\ell e^{-(1-|r|)k})\) including the weight.
Finally
\[
   \sqrt\ell\,\Et_r[e^{|r|x}\one_{x>B\ell}]
      \le \sqrt\ell\,e^{-B\ell}\Et_r e^{(1+|r|)x}
            =o(1)
\]
for \(B\) sufficiently large, by \eqref{eq:mertens}.

For negative \(x\) and \(r<0\), the unit interval bound alone
suffices because \(e^{|r|x}\) decays. For \(r=0\), on
\(-k-1\le x<-k\), \(k\ge0\), the event requires
\(|U|\ge c_I e^k\). Replacing \(U\) by \(U_0\) at half this
level and using the conditional interval bound gives a scaled
probability
\[
          \ll_I \Qt_0(|U_0|\ge c_I e^k/2)
                       +\sqrt\ell L^{-c}e^{-qk}
          \ll_I (1+\sqrt\ell L^{-c})e^{-qk}
\]
by the uniform \(q\)-moment. This completes the truncations.

For \(r<0\) the limiting integral for \(\sigma K>0\) is
\(\int_{-\infty}^{-\log |K|}e^{-rx}\,dx=|K|^r/|r|\).
It is zero on the opposite sign. Its expectation is finite by
Proposition~\ref{prop:small} and positive by the equivalence
in Theorem~\ref{th:ratio}. For \(r=0\) the integral is
\(|I|\one_{\{\sigma K>0\}}\). With the prefactor in
\eqref{eq:ll} these give \eqref{eq:smalldev} and
\eqref{eq:central}, again uniformly by the subsequence argument.

%% file: constants.tex
\section{Scaling and integer moments}\label{sec:constants}

The same constants admit a useful check without separating signs.

\subsection{Changing the terminal cutoff}

For \(0<c\le1\) and a standard normal \(N\) independent of a
copy \(K'_{r,j}\), jointly as processes on \(0\le u\le1\),
\begin{equation}\label{eq:scale}
 (K_{r,j}(cu))_j\ \overset{d}=\quad
 \left(c^{j-1}e^{\sqrt{\log(1/c)}N-(r-1/2)\log(1/c)}
                 K'_{r,j}(u)\right)_j .
\end{equation}
Indeed, use the cutoff \(X^c\) in \eqref{eq:paths}. The original
sums at time \(cu\) are the corresponding sums at cutoff \(X^c\)
and time \(u\), multiplied by \(c^{j-1}\). The change in the
denominator gives the independent factor \(F_{X^c}/F_X\).
Apply Theorem~\ref{th:ratio} at the smaller cutoff and
\eqref{eq:lates} to obtain \eqref{eq:scale}.
For \(r>0\) the \(r\)-th moment of the lognormal factor is
\(c^{a(r)}\), as required by the change from \(L\) to \(cL\)
in the moment formulas.

\subsection{One random variable on each edge}

Let \(D_\theta\) be the sum of the points of a Poisson process
of intensity \(\theta\,dt/t\) on \((0,1]\), with \(D_0=0\).
The sum is finite almost surely by its expectation. For
\(\theta>0\),
\begin{equation}\label{eq:dick}
       \PP(D_\theta\le v)
          =\frac{e^{-\gn\theta}}{\Gamma(1+\theta)}\,v^\theta,
                         \qquad 0\le v\le1 .
\end{equation}
For \(0<v\le1\) the event requires no point above \(v\), and
the sum below, after division by \(v\), has the original law.
This gives a constant times \(v^\theta\). The Laplace transform
at \(s>0\) is
\(\exp(\theta\int_0^1(e^{-st}-1)\,dt/t)\sim
e^{-\gn\theta}s^{-\theta}\) as \(s\to\infty\), giving the
constant by integration on \([0,1]\).
Here the integral equals \(-\log s-\gn+o(1)\), for instance by
integration by parts and \(\Gamma'(1)=-\gn\).
There are no atoms, since conditional on at least one point above
\(\delta\) the sum has a density and the complementary probability
tends to zero.

\begin{prop}\label{prop:integer}
Let \(m\) be a positive integer with \(m\le r\), and \(0<u_i\le1\).
Choose available indices \(j_i\). Take independent copies of
\(D_1\) on all unordered pairs \(\{i,k\}\), denoted by
\(D_{ik}=D_{ki}\), and independent copies \(D_i\) of \(D_{r-m}\)
on the vertices, independent also of the pairs. Put
\[
           V_i=D_i+\sum_{k\ne i}D_{ik},\qquad
           b_1(x)=\one_{x>0},\qquad b_2(x)=x_+ .
\]
Then
\[
            \EE\prod_{i=1}^m K_{r,j_i}(u_i)
                     =\EE\prod_{i=1}^m b_{j_i}(u_i-V_i).
\]
\end{prop}
\begin{proof}
Form \(\EE\prod_i G_r(z_i)\) using \eqref{eq:G}.
For \(a_i=e^{-z_it}\) the exponent under the integral against
\(dt/t\) is
\[
 \sum_i\big(r(a_i-1)-\tfrac12(a_i^2-1)\big)
      +\tfrac12\left(\sum_i(a_i-1)\right)^2
   =(r-m)\sum_i(a_i-1)+\sum_{i<k}(a_i a_k-1).
\]
This is exactly the logarithm of the joint Laplace transform
of the \(V_i\) after integration. In the truncated inversions
we can thus take expectations first. Passing to the limit on
the left is justified by convergence in \(m\)-th mean from
Section~\ref{sec:limits} and H\"older's inequality. On the right
the individual truncated inverse kernels at \(x=u_i-V_i\le1\)
are bounded uniformly in \(x\) and the truncation. For \(j_i=2\)
use absolute convergence. For \(j_i=1\) use the integrable real part
of \(1/(1+i\tau)\) and the uniform bound on
\(\int_1^T\sin(\tau x)\,d\tau/\tau\), replacing the imaginary
part by \(-1/\tau\) at a bounded cost on \([1,T]\).
The inverse equals \(b_{j_i}\) away from zero and
\(\PP(V_i=u_i)=0\), including the degenerate case \(r=m=1\).
Bounded convergence proves the assertion.
\end{proof}

For \(m=1\) this gives, when \(r>1\),
\[
 \EE K_{r,1}(u)=\frac{e^{-\gn(r-1)}u^{r-1}}{\Gamma(r)},
 \qquad
 \EE K_{r,2}(u)=\frac{e^{-\gn(r-1)}u^r}{\Gamma(r+1)} .
\]
At \(r=1\) the second formula still holds, and \(\alpha(1)=1\).
For \(r=m=2\) there is one common \(D_1\) with density
\(e^{-\gn}\) on \([0,1]\). Since \(\alpha(2)=e^{\gn}6/\pi^2\),
\[
  \alpha(2)\EE K_{2,1}(1)^2=\frac6{\pi^2},\qquad
  \alpha(2)\EE K_{2,2}(1)^2=\frac6{\pi^2}\int_0^1(1-t)^2\,dt
                             =\frac2{\pi^2}.
\]
This recovers \eqref{eq:second} with the factor \(L^2/4\) restored.
In general for \(r=m\ge2\) the pair variables have constant
density on the region contributing to the integral. The factor
\(e^{-\gn\binom m2}\) cancels that of \(\alpha(m)\), leaving the
convergent Euler product in \eqref{eq:mertens} times an integral
over \(t_{ik}\ge0\), \(\sum_{k\ne i}t_{ik}\le u_i\) for each \(i\),
with integrand \(\prod_{i:j_i=2}(u_i-\sum_{k\ne i}t_{ik})\).

For example, write \(P_3=\prod_p(1-1/p)^3(1+3/p)\).
The ordinary third moments satisfy
\[
 \EE A(X)^3\sim\EE C(X)^3\sim\tfrac14 P_3 L^3,\qquad
 \EE S(X)^3\sim\tfrac{11}{3840}P_3 L^6 .
\]
Indeed the three edge variables \(x,y,z\) are nonnegative and
their pairwise sums are at most one. For each of the two
symmetric integrands \(W=1\) and
\(W=(1-x-y)(1-x-z)(1-y-z)\), the integral is
\[
       6\int_0^{1/2}\int_y^{1-y}\int_0^y
                 W(x,y,z)\,dz\,dx\,dy
          =\tfrac14\quad\text{and}\quad\tfrac{11}{480},
              \quad\text{respectively}.
\]
The second one must be multiplied by \(L^3/8\) in passing from
\(2S(X)/L\) back to \(S(X)\).

%% file: signs.tex
\section{Sign frequencies and the two upper envelopes}\label{sec:signs}

Return to the original probabilities, \(r=0\). Write
\[
           W(s)=\frac{2S(x_s)}{e^s F_{x_s}},\qquad
           Z(s)=\sum_{p\le x_s}f(p)\operatorname{arctanh}(p^{-1/2}).
\]
Thus
\begin{equation}\label{eq:split}
      \log|S(x_s)|=\frac s2+ Z(s)+\log|W(s)|+O(1)
                         \quad(s\ge1)
\end{equation}
by the calculation in \eqref{eq:dmean}.
For the offsets in Theorem~\ref{th:sign}, set \(X=x_{s+h_m}\)
and \(u_i=e^{h_i-h_m}\). Then
\begin{equation}\label{eq:offset}
      W(s+h_i)=\frac{\sfT_X(u_i)}F\,
                         \frac{F}{u_i F_{X^{u_i}}}.
\end{equation}
By Theorem~\ref{th:ratio} and \eqref{eq:lates}, the limiting
vector consists of \(K_{0,2}(u_i)\) times positive random factors,
all given by the same Brownian noise. No coordinate is zero almost
surely. The logarithm of \(|W(s)|\) is therefore tight, and
\(Z(s)/\sqrt s\) has in the joint limit a standard normal law
independent of this whole vector. In fact
\(Z(s+h_m)-Z(s)\) has bounded second moment, and
\((s+h_m)/s\to1\). This proves the distributional assertions of
Theorem~\ref{th:sign} with the law in \eqref{eq:constants}.

\subsection{Separation in double logarithmic time}

For \(1\le H\le s\), use \(V=e^H\), \(X=x_s\) in
Proposition~\ref{prop:recent}. We obtain a random variable
\(W_H(s)\), measurable with respect to the signs of primes
\(x_{s-H}<p\le x_s\), such that for some \(c>0\),
\begin{equation}\label{eq:forget}
             \EE |W(s)-W_H(s)|^{1/3}\ll e^{-cH}.
\end{equation}
Take any bounded Lipschitz function \(\phi\) of the real vector
of length \(m\), and put \(Y(s)=\phi((W(s+h_i))_i)\).
Then for \(t\ge s\ge1\),
\begin{equation}\label{eq:cov}
               |\Cov(Y(s),Y(t))|\ll_{\phi,\boldsymbol h} e^{-c(t-s)}.
\end{equation}
Indeed, for \(t\ge s+h_m+1\) replace each coordinate at the
later time by its approximation with \(H=t-s-h_m\).
The resulting vector is independent of the earlier one.
Boundedness and the Lipschitz property give an error in mean at
most a constant times the sum of the \(1/3\)-moments of the errors.
For smaller separations enlarge the constant.

Integrating \eqref{eq:cov}, or summing it on a fixed progression,
bounds the variance of the empirical average by \(O(1/T)\)
or \(O(1/N)\), respectively. Any bounded initial segment can
be omitted. The mean tends to the expectation in the limiting
law of \eqref{eq:offset}. Chebyshev's inequality and
Borel--Cantelli along squares yield almost sure convergence.
Boundedness fills the gaps. Now squeeze each orthant indicator
between bounded Lipschitz functions differing only near the
coordinate hyperplanes, using a countable sequence of widths
decreasing to zero. Since these hyperplanes have limiting
measure zero, the almost sure assertions of Theorem~\ref{th:sign}
follow.

\subsection{An observation of each sign near an extreme}

The independent centred summands of \(Z\) are bounded and
\(\Var Z(s)=s+O(1)\). Kolmogorov's law of the iterated logarithm
for independent variables applies, since the uniform bound on
each summand is \(o(\sqrt{v/\log\log v})\) when the cumulative
variance \(v\) tends to infinity. In particular almost surely
\[
                   \limsup_{s\to\infty}
                \frac{Z(s)}{\sqrt{2s\log\log s}}=1 .
\]
Indeed \(s\) runs through the full sequence of prime cutoffs,
and replacing cumulative variance by \(s\) in the normalization
has ratio tending to one.

First the positive part of \(\log|W(s)|\) is
\(O(\log s)\) almost surely for all large \(s\).
To see this take \(X=x_{n+1}\) and \(e^{-1}\le u\le1\) in
the identity underlying \eqref{eq:offset}. The first factor
\(\sup_u|\sfT_X(u)|/F\) has bounded \(1/3\)-moment by
Section~\ref{sec:limits}. The maximum of \(F/F_{X^u}\) has
bounded second moment. These are positive products taken in
reverse order over \(X^{1/e}<p\le X\), a martingale with
terminal second moment \(\prod(1+1/p)\ll1\). Apply Doob's
inequality. Hence \(\sup_{n\le s\le n+1}|W(s)|\) has bounded
\(1/4\)-moment by H\"older and monotonicity of moments.
Apply Markov's inequality at \(n^8\) and Borel--Cantelli.
The upper bounds in Theorem~\ref{th:lil} now follow
from \eqref{eq:split}.

For each sign choose a nonnegative Lipschitz function supported
on a compact subinterval of that half-line and with strictly
positive expectation under the law of \(K_{0,2}(1)\).
Partition \([2^k,2^{k+1})\) into consecutive intervals of lengths
between \(2^{3k/4}\) and \(2^{3k/4}+1\), allowing a final merger
so the last length is at most twice this upper bound.
On each interval average the function of \(W(n)\) over the
integers there. For large \(k\) the means are bounded below by
a positive constant and the variances are \(O(2^{-3k/4})\)
by \eqref{eq:cov}. The chance of an interval missing either
support is \(O(2^{-k/2})\) after summing over the \(O(2^{k/4})\)
intervals. Thus almost surely each interval at all sufficiently
large \(k\) contains an integer of each prescribed type.

On any one interval the variance of the increment of \(Z\) is
\(O(2^{3k/4})\). The exponential maximal inequality for independent
signs, as in the proof of \eqref{eq:mart}, shows that the chance
of departing from the left-hand value by more than \(2^{7k/16}\)
is at most \(2\exp(-c2^{k/8})\). This is summable even after
the union over the intervals. Almost surely a sequence attaining
the upper limit of \(Z\) can therefore be replaced, for each sign,
by integers in the same intervals with the corresponding
\(W\)-values in the chosen compact support. The change in \(Z\)
is \(o(\sqrt s)\), the normalizations have ratio tending to one,
and the new \(\log|W|\) is bounded. Equation~\eqref{eq:split}
proves both lower bounds in Theorem~\ref{th:lil}.

%% file: coupling.tex
\section{Fluctuations of the discrete counts}\label{sec:couple}

We prove Theorem~\ref{th:asip}. The input from the prime signs
will be a coupling in which all but finitely many observations
on a fixed progression agree with those of a stationary process.
The estimate at zero in Proposition~\ref{prop:small} is used here
to pass from values to signs.

\subsection{One noise for all the observations}

Let \(\mathcal W\) be a real white noise on \(\R\) with Lebesgue
control measure. At each fixed \(s\) use the version of \(G_0\)
in \eqref{eq:G} with Gaussian integral
\[
           \int_{-\infty}^s k_z(v-s)\,d\mathcal W(v),
        \qquad k_z(v)=\exp(-z e^v)-1 .
\]
This has the required law by \(t=e^{v-s}\). Denote the resulting
product by \(G_s^*(z)\), the inverse at \(u=1\) for \(j=2\) by
\(Y(s)\), and its sign by \(D(s)\). These variables are obtained
by translating a single measurable function of the past of the
noise, by the construction with dyadic inverse integrals. We use
only countably many times simultaneously.

There is a coupling of the prime signs and \(\mathcal W\) and
a constant \(c>0\) such that at every fixed \(s\ge2\),
\begin{equation}\label{eq:coupled}
               \PP(\Sigma(s)\ne D(s))\ll e^{-cs}.
\end{equation}
We will also use an approximation \(D_H(s)\), depending only
on the noise on \((s-H,s]\), with
\begin{equation}\label{eq:gaussrecent}
              \PP(D_H(s)\ne D(s))\ll e^{-cH}
                       \qquad(s\in\R,\ H\ge1).
\end{equation}

For Gaussian approximation by blocks of primes with the frequency
held fixed on each block, see Saksman and Webb
\cite[Theorem 7 and Section 3]{SWprime},
\cite[Section 3, Definition 3.3]{SWprime2} in the phase model.
Here we use one real noise in the variable \(\log\log p\).
Divide each \((n,n+1]\), \(n\ge1\)
an integer, into \(\lceil e^{2n}\rceil\) intervals of equal
length. On each such interval \(I\) couple
\[
       T_I=\sum_{\log\log p\in I}\frac{f(p)}{\sqrt p}
                \quad\text{and}\quad \mathcal W(I).
\]
For every fixed \(A>0\) the variance of \(T_I\) is
\(|I|+O_A(e^{-An})\), by partial summation using \eqref{eq:pnt}.
The absolute third moments of its summands sum to
\(O(\exp(-e^n/2))\). By Berry--Esseen, the distribution functions
of \(T_I\) and the normal of variance \(|I|\) differ by
\(O_A(e^{-An})\) for every \(A\). Use increasing quantiles to
couple them, so that
\begin{equation}\label{eq:quant}
                   \|T_I-\mathcal W(I)\|_2\ll_A e^{-An}
                         \quad\text{for every }A>0.
\end{equation}
Indeed, for quantiles from the same uniform variable the mean
absolute difference equals the integral of the absolute difference
of the distribution functions, by integrating the disagreement
of threshold indicators. On \([-e^{Bn},e^{Bn}]\) use the
distribution function bound with arbitrarily large \(A\), and
outside use the bounded fourth moments and take \(B\) large.
Interpolate between the first and fourth moments. The fourth
moment bound follows by expansion for the signs.

Take the couples independently on different intervals. Within an
interval draw the prime signs conditionally on \(T_I\) and fill
out the white noise conditionally on \(\mathcal W(I)\), using
independent auxiliary randomness. Use independent signs and noise
on the remaining initial part. This gives the prescribed marginal
laws on one space, with no change of the coupling as \(s\) grows.

\subsection{A rate before taking signs}

For \(X=x_s\), \(z=1+i\tau\), write \(P_s(z)=\log R_X(z)\) and
\(Q_s(z)=\log G_s^*(z)\), with the logarithms given by their
expansions. For \(M\ge1\), \(|\tau|\le M\), we have
\begin{equation}\label{eq:lograte}
            \|P_s(z)-Q_s(z)\|_2\ll (1+M)e^{-c_0s}
\end{equation}
for an absolute \(c_0>0\). Here are details of the estimates.
In the logarithm at the primes the terms of degree at least
three contribute at most \(O((1+M)e^{-s})\) in total. Indeed
\(|e^{-kzt_p}-1|\le k |z|t_p\), and
\(\sum_p (\log p)p^{-3/2}<\infty\). The first two degrees
are the prime sums with weights \(k_z(\log\log p-s)\) and
\(-k_{2z}(\log\log p-s)/2\) and multipliers \(f(p)/\sqrt p\)
and \(1/p\), respectively. The second weights correspond to
the deterministic integral against \(dv\) in \(Q_s\).

For \(v\le s/2\) these sums and their limiting integrals cost
\(O((1+M)e^{-s/2})\) in \(L^2\), using
\(|k_z(v-s)|\le |z|e^{v-s}\) and
\(\sum_{p\le x}(\log p)/p\ll\log x\).
On \(s/2<v\le s\), both kernels are bounded by two and have
derivatives \(O(1+M)\). On full intervals of our partition
they can be replaced by their left endpoint values at a cost
\(O((1+M)(1+s)e^{-s})\) in \(L^2\), by the maximal interval
length there and the total mass \(O(1+s)\). On the at most
two cut intervals at the ends the \(L^2\) cost is
\(O(e^{-s/2})\), using the variance bound for the full intervals.
For the constant weights, sum \eqref{eq:quant} and the variance
errors over the \(O(e^{2n})\) intervals in each unit of time.
This proves \eqref{eq:lograte}.

The inequality
\[
     |e^a-e^b|\le |a-b|\,\big(e^{\Re a}+e^{\Re b}\big)
\]
and the polynomial moment bounds in Lemma~\ref{lem:prod} and
\eqref{eq:G} give, uniformly in the same range,
\[
           \EE |R_X(z)-G_s^*(z)|
                       \ll (2+M)^C e^{-c_0s}.
\]
Integrate on \(|\tau|\le M\) with weight \(e^z/z^2\).
Take \(M\) a power of two comparable to \(e^{\epsilon s}\)
with \(\epsilon>0\) sufficiently small. The truncation errors for
\(W(s)\) and \(Y(s)\) have \(1/3\)-moments exponentially small
in \(s\) by \eqref{eq:trunc} and the limiting band estimates of
Section~\ref{sec:limits}. Thus
\(\EE|W(s)-Y(s)|^{1/3}\ll e^{-c_1s}\) for some \(c_1>0\).
For \(a>0\) a sign error costs at most
\[
           \PP(|Y(s)|\le a)+a^{-1/3}\EE|W(s)-Y(s)|^{1/3}.
\]
Use Proposition~\ref{prop:small} and \(a=e^{-c_1s}\)
to obtain \eqref{eq:coupled}.

For \eqref{eq:gaussrecent} omit the noise and drift before \(s-H\)
in \(G_s^*\) and keep \(|\tau|\le M\) with \(M\) dyadic of order
\(e^{\epsilon H}\). Take the sign of this truncated integral,
choosing \(+1\) at zero. The error in the logarithm on this band
is \(O((1+M)e^{-H})\) in \(L^2\) by the same kernel bound.
The truncated exponential still has polynomial second moments by
\eqref{eq:G}. The preceding argument for the integral and its
sign proves \eqref{eq:gaussrecent}.

\subsection{Approximation on the progression}

Write \(s_n=s_0+nh\) and
\[
        U_n=\one_{\{(D(s_n+h_i))_{i\le m}\in E\}}-p_E
                       \qquad(n\in\Z).
\]
The process is stationary. By \eqref{eq:coupled} and
Theorem~\ref{th:sign}, the joint sign law in one window is
\(\pi_{\boldsymbol h}\), so \(\EE U_n=0\). Also
\begin{equation}\label{eq:finitely}
             N_E(k)-k p_E=\sum_{n=1}^k U_n+O(1)
                                  \quad\text{almost surely}
\end{equation}
by summability of the mismatch probabilities.

Take as innovations the restrictions of the white noise to
\((s_{n-1}+h_m,s_n+h_m]\), translated to a common interval of
length \(h\). They are independent and identically distributed,
and \(U_n\) is a measurable function of the innovation at \(n\)
and its predecessors. The restrictions may be represented by
their integrals on a countable orthonormal basis. Replace all
innovations at indices at most zero by an independent copy to
obtain \(U_n'\). By \eqref{eq:gaussrecent}, taking \(H=nh-h_m\)
for large \(n\), the two variables are approximated by the same
recent observation. Hence for constants \(C,c>0\),
\[
             \|U_n-U'_n\|_1\le C e^{-cn}\qquad(n\ge1).
\]
This also gives exponential decay of the covariances, by
independence of \(U_n'\) from \(U_0\). In particular
\begin{equation}\label{eq:asymvar}
 \sigma_E^2=\sum_{j\in\Z}\EE U_0 U_j,\qquad
              \EE\left(\sum_{n=1}^k U_n\right)^2
                          = k\sigma_E^2+O(1).
\end{equation}

For precision, the strong approximation theorem we use is
\cite[Theorem 1, (2)--(6)]{CDM}. In its bounded case a centred
function of the present and past independent innovations with
the above \(L^1\) coupling bound has a copy whose first \(k\)
terms sum to the sum of \(k\) independent centred normals of
variance \(\sigma_E^2\), with error \(O((\log k)^2)\) almost
surely. Here their \(\gamma_1=1\), \(\gamma_2=\infty\).
Dividing by a sufficiently large constant before application
gives their (4) with unit prefactor for every \(n\ge1\).
The variance is identified by \eqref{eq:asymvar}. One may join
this coupling to \eqref{eq:finitely} by taking conditional laws
given the sequence \((U_n)_{n\ge1}\), since all variables admit
standard Borel realizations. This keeps the law of the primes
unchanged.

\subsection{Why the variance is positive}

Suppose \(\sigma_E^2=0\). Let \(T\) shift the independent noise
blocks by one step, with \(U_n=U_0\circ T^n\).
By \eqref{eq:asymvar} the partial sums
\(P_k=\sum_{n=0}^{k-1}U_n\) are bounded in \(L^2\).
A subsequence of their arithmetic means has a weak limit \(g\)
in that space. Since \(P_k-P_k\circ T=U_0-U_k\) and the averages
of the \(U_k\)'s tend to zero in \(L^2\), we have
\(g-g\circ T=U_0\). Thus
\[
                   e^{2\pi i g\circ T}
                          = e^{2\pi i p_E}e^{2\pi i g}.
\]
The shift of independent blocks is mixing, by approximation in
\(L^2\) by functions of finitely many blocks. The correlation
of \(e^{2\pi i g}\) with its \(n\)-step translate must tend to
the squared modulus of its mean. The displayed equation gives
a unit complex exponential with no limit, since \(0<p_E<1\).
This contradiction proves positivity. Realize the independent
normals as the increments of \(\sigma_E B_E\), adding independent
bridges between integer times. In view of \eqref{eq:finitely}
this proves Theorem~\ref{th:asip}.